\documentclass[11pt]{amsart}
\pdftrailerid{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{maintheorem}{Theorem}{Theorems}

\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\conv}{conv}
\newcommand{\Nid}{N_{\mathrm{id}}}
\newcommand{\Nlin}{N_{\mathrm{lin}}}
\newcommand{\Nnm}{N_{\mathrm{nm}}}

\begin{document}

\title[Capacity of a Hebbian linear-attention memory]{Capacity of a Hebbian linear-attention memory:\\ identification against reconstruction}
\author{Kunal Tyagi}

\begin{abstract}
A Hebbian linear-attention head stores $N$ pairs of unit vectors as $W=\sum_j v_{\pi(j)}k_j^{\top}$ and answers the query $k_i$ with $Wk_i$. We ask how large $N$ can be when keys and values are fixed in advance and retrieval must succeed for every binding $\pi$. Let $B$ and $s$ be the larger and the smaller of the key and value widths. For identification of the correct value we prove $N<32B\sqrt s+1$ and $\limsup N/(B\sqrt s)\le 4\sqrt2$, and $4\sqrt2(1-\gamma)$ under a raw score margin $\gamma\in(0,1)$. Explicit codes built from affine lines and polynomials of degree at most $D$ give $\liminf N/(B\sqrt s)\ge(1-2\gamma)/(4D)$ when $B\le s^{D/2}$. For equal widths $d$ this gives $N\ge(1/8-o(1))d^{3/2}$. If the smaller width is two, the capacity is exactly $B+1$, even when a different linear map may be used for each binding. For reconstruction within a common radius $\varepsilon\le1$ at equal widths, the capacity has order $d\max\{(d/\log d)^{1/3},\min(\sqrt d,(1-\varepsilon^2)^{-1})\}$, uniformly in $\varepsilon$. For fixed $\varepsilon<1$ it is therefore smaller than the identification capacity by a polynomial factor. We also find the order of the capacity under a normalized margin, and the exact capacity for exact recall after normalization.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
Linear attention replaces the softmax by a kernel and keeps a matrix-valued state that is updated by outer products \cite{KVPF20,SIS21}. In its simplest form the state after reading $N$ pairs $(k_j,u_j)$ is $W=\sum_j u_jk_j^{\top}$, and the answer to a query $k$ is $Wk$. This is a linear associative memory with a Hebbian write.

Guo, Hardikar, Dennis, Patil and Shabahang \cite{GHDPS26} asked how many associations such a memory can hold when the representations are chosen with care rather than at random. They fix $N$ distinct unit keys $k_1,\dots,k_N\in\R^{d_k}$ and $N$ distinct unit values $v_1,\dots,v_N\in\R^{d_v}$. For a binding $\pi\in S_N$ the memory is $W_\pi=\sum_j v_{\pi(j)}k_j^{\top}$, and the query $k_i$ should retrieve $v_{\pi(i)}$. Retrieval must succeed for every binding and every query. The largest $N$ for which this is possible is the permutation-independent capacity. Two retrieval criteria are central here. \emph{Identification} asks that the read $y=W_\pi k_i$ be strictly closer to $v_{\pi(i)}$ than to every other value. \emph{Reconstruction within a common radius} $\varepsilon$ asks that $\|y-v_{\pi(i)}\|\le\varepsilon<\|y-v_b\|$ for all $b\ne\pi(i)$, with one $\varepsilon$ for all reads and all bindings.

For equal widths $d$, the authors of \cite{GHDPS26} proved that exact reconstruction has capacity $d$, that identification has capacity at least $d^{3/2}/64$, and that reconstruction within any fixed radius has capacity of order at least $d^{4/3}/(\log d)^{1/3}$. They also proved that any memory whose read is a linear function of the query, with the linear map chosen separately for each binding, identifies at most $\max\{83,3d_kd_v\}$ associations. They asked whether identification and reconstruction have different exponents, whether the simplex bound is sharp in the plane, how a prescribed score margin changes the capacity, and what the capacity is after output normalization. This paper answers these questions for the Hebbian read. The questions that remain are collected in \cref{sec:open}.

\subsection{Main results}
Write $B=\max(d_k,d_v)$ and $s=\min(d_k,d_v)$. Capacities are defined precisely in \cref{sec:model}.

\begin{maintheorem}[Identification, upper bound]\label{thm:A}
Let $\Nid(d_k,d_v)$ be the identification capacity. Then $\Nid(d_k,d_v)<32B\sqrt s+1$ for all widths, and
\[
 \limsup_{s\to\infty}\frac{\Nid(d_k,d_v)}{B\sqrt s}\le 4\sqrt2 .
\]
If every score difference $\ip{y}{v_{\pi(i)}-v_b}$ must be at least $\gamma\in(0,1)$, the constant $4\sqrt2$ improves to $4\sqrt2(1-\gamma)$.
\end{maintheorem}

\begin{maintheorem}[Identification, explicit codes]\label{thm:B}
Fix integers $r\ge2$ and $D\ge2$ and a margin $0\le\gamma<1-1/r$. As $s\to\infty$ with $s\le B\le s^{D/2}$, there are explicit keys and values identifying every binding with score differences at least $\gamma$ (strictly positive if $\gamma=0$), with
\[
 N\ge\bigl(1-o(1)\bigr)\frac{1-1/r-\gamma}{rD}\,B\sqrt s .
\]
In particular $\Nid(d,d)\ge(1/8-o(1))d^{3/2}$.
\end{maintheorem}

\Cref{thm:A,thm:B} show that the identification capacity has order $B\sqrt s$ whenever $B$ is at most a fixed power of $s$. The planar case is settled exactly, also for the larger class of reads considered in \cite{GHDPS26}.

\begin{maintheorem}[The planar case]\label{thm:C}
If $\min(d_k,d_v)=2$, then the identification capacity equals $\max(d_k,d_v)+1$. This holds for the Hebbian read and also when the read at $k_i$ under the binding $\pi$ is $A_\pi k_i$ for an arbitrary matrix $A_\pi$ chosen after $\pi$.
\end{maintheorem}

For the next result the margin is measured relative to the length of the read.

\begin{maintheorem}[Normalized margin]\label{thm:D}
Let $0<\gamma\le1$. Suppose that for every binding $\pi$ and every query $i$ the read $y=y_i^\pi$ is nonzero and satisfies $\ip{y}{v_{\pi(i)}-v_b}\ge\gamma\|y\|$ for all labels $b\ne\pi(i)$. Then
\[
 N\le\frac{\bigl(\sqrt{d_k+36}+\sqrt2\,\bigr)^2}{\gamma^2}.
\]
For equal widths $d$ the capacity under this criterion is of order
\[
 d\min\{\sqrt d,\gamma^{-2}\},
\]
uniformly in $0<\gamma\le1$.
\end{maintheorem}

The main result on reconstruction is a uniform two-sided estimate. Put $b_d=(d/\log d)^{1/3}$ and $\Delta=1-\varepsilon^2$.

\begin{maintheorem}[Common radius]\label{thm:E}
Let $C_d(\varepsilon)$ be the capacity for reconstruction within the common radius $\varepsilon$ at equal widths $d$. There are absolute constants $c,C>0$ and $d_0$ such that for all $d\ge d_0$ and all $0<\varepsilon\le1$,
\[
 c\,d\max\{b_d,\min(\sqrt d,\Delta^{-1})\}\le C_d(\varepsilon)\le C\,d\max\{b_d,\min(\sqrt d,\Delta^{-1})\},
\]
with $\Delta^{-1}=\infty$ at $\varepsilon=1$. For each fixed $\varepsilon>1$, $C_d(\varepsilon)$ has order $d^{3/2}$. After normalization of the read, the capacity at equal widths $d$ has order $d^{3/2}$ for each fixed $0<\varepsilon<\sqrt2$. For arbitrary widths it equals $\min(d_k,d_v)+1$ at $\varepsilon=\sqrt2$, and $\min\{\min(d_k,d_v)+1,\lceil2/(\varepsilon^2-2)\rceil\}$ for $\varepsilon>\sqrt2$.
\end{maintheorem}

For fixed $\varepsilon<1$ the capacity in \cref{thm:E} has order $d^{4/3}/(\log d)^{1/3}$. By \cref{thm:A,thm:B} the identification capacity has order $d^{3/2}$. So the two criteria have different exponents. The exponent $4/3$ is that of the probabilistic construction in \cite{GHDPS26}, which we show is optimal up to constants for every fixed radius below one. As $\varepsilon$ increases to one the capacity rises continuously, in the sense of orders, to $d^{3/2}$. The constants in \cref{thm:E} are large, and the separation of exponents is a statement about growth rates, not about moderate widths; see \cref{rem:constants}.

\begin{maintheorem}[Exact recall]\label{thm:F}
If the read must be a positive multiple of its target, the capacity of one head is $d_k+1$ for all $d_k\ge1$ and $d_v\ge2$. With $H$ heads of key width $d_k$, value width $d_v\ge2$ and a freely chosen linear output projection, exact reconstruction has capacity exactly $Hd_k+1$.
\end{maintheorem}

\Cref{tab:summary} lists the results for equal widths.

\begin{table}[tb]
\centering
\caption{Orders of the capacity for equal key and value widths $d$, with $b_d=(d/\log d)^{1/3}$ and $\Delta=1-\varepsilon^2$. The identification entry also holds with explicit constants; see \cref{thm:A,thm:B}.}\label{tab:summary}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Criterion & Capacity & Source\\
\midrule
Exact, raw read & $d$ & \cite[Thm.~25]{GHDPS26}\\
Exact, normalized read & $d+1$ & Thm.~\ref{thm:F}\\
Identification & $\asymp d^{3/2}$ & Thms.~\ref{thm:A}, \ref{thm:B}\\
Normalized margin, $0<\gamma\le1$ & $\asymp d\min\{\sqrt d,\gamma^{-2}\}$ & Thm.~\ref{thm:D}\\
Radius, $0<\varepsilon\le1$ & $\asymp d\max\{b_d,\min(\sqrt d,\Delta^{-1})\}$ & Thm.~\ref{thm:E}\\
Radius, fixed $\varepsilon>1$ & $\asymp d^{3/2}$ & Thm.~\ref{thm:E}\\
Normalized radius, fixed $\varepsilon<\sqrt2$ & $\asymp d^{3/2}$ & Thm.~\ref{thm:E}\\
Normalized radius, $\varepsilon=\sqrt2$ & $d+1$ & Thm.~\ref{thm:E}\\
Normalized radius, $\varepsilon>\sqrt2$ & $\min\{d+1,\lceil 2/(\varepsilon^2-2)\rceil\}$ & Thm.~\ref{thm:E}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to earlier work}
The model, the notion of permutation-independent capacity and the questions are those of \cite{GHDPS26}. Several of our statements contain results of that paper, and several of our tools are taken from it.

\emph{Earlier results contained in ours.} The root-block construction of \cite[Thm.~31]{GHDPS26} gives $\Nid(m,m)\ge m^{3/2}/8+m$ when $m\ge64$ is a power of four, with score differences at least $3/(2\sqrt m)$. \Cref{thm:B} extends the constant $1/8$ to all large $d$ and to unequal widths, and adds a margin bounded away from zero. The probabilistic construction in the proof of \cite[Thm.~35]{GHDPS26} gives the lower bound $c\,db_d$ in \cref{thm:E}. Their theorem is stated for fixed $\varepsilon$. In \cref{sec:radiuslower} we give a self-contained proof that the same construction attains this size for all $0<\varepsilon\le1$, with $\varepsilon$ entering only through one scale factor. The lower bound $\max(d_k,d_v)+1$ in \cref{thm:C} is part of \cite[Thm.~47]{GHDPS26}. The lower bound $d_k+1$ in the one-head part of \cref{thm:F} is \cite[Example~30]{GHDPS26}, and \cite[Remark~37]{GHDPS26} gives the matching upper bound when all reads are the same positive multiple of their targets. The key-dimension bound \cite[Thm.~59]{GHDPS26} gives the upper half of the multi-head statement in \cref{thm:F}, and \cite[Cor.~61]{GHDPS26} gives $Hd_k\le N\le Hd_k+1$.

\emph{Tools taken from earlier work.} The exact computation of the worst binding by anti-sorted pairing is their rearrangement oracle \cite[App.~A.1, Lemma~38, Thm.~39 and Remark~40(i)]{GHDPS26}. \Cref{lem:gap} sharpens their uniform identification criterion \cite[Lemma~10]{GHDPS26} when all correlations are nonnegative. \Cref{lem:simplex} restates their simplex identities \cite[Lemma~29]{GHDPS26} and \cite[Example~30]{GHDPS26}. The lift of \cref{lem:lift} is a variant of \cite[Lemma~12]{GHDPS26}. Root blocks and their row identities are \cite[Def.~15, Lemma~16, Prop.~17]{GHDPS26}. \Cref{thm:rigid} extends their coefficient rigidity \cite[Lemma~9]{GHDPS26} from exact equality to positive multiples, and its first step is their exchange argument. The polynomial codes in \cref{sec:codes} are the deterministic compressed-sensing matrices of DeVore \cite{DeV07}.

\emph{What is new.} The upper bounds in \cref{thm:A,thm:D,thm:E}, the matching codes for unequal widths and margins, the planar upper bound, and the normalized-margin and normalized-radius results are new. In \cref{thm:F} two statements are new: the upper bound $d_k+1$ for exact recall after normalization when the positive multiple may depend on the read, which answers the question at the end of \cite[Sec.~8]{GHDPS26}, and the multi-head lower bound $Hd_k+1$.

\emph{One binding against all bindings.} At equal widths, the requirement that every binding be retrieved limits the capacity to order $d^{3/2}$. For a single fixed binding, outer-product memories with random codes hold far more. Nichani, Lee and Bietti \cite[Thm.~1]{NLB24} showed that, for random unit keys and values in $\R^d$, the Hebbian sum retrieves all $N$ associations of one injective map by the largest inner product with high probability when $d^2$ exceeds $N$ by a suitable power of $\log N$. For isotropic Gaussian codes, Barnfield, Kim, Nichani, Lee and Lu \cite[Thm.~1]{BKNLL26} proved that, as $n,d\to\infty$, some linear memory retrieves all $n$ associations by the largest score with probability tending to one if $\liminf d^2/(n\log n)>2$, and that none does if $\limsup d^2/(n\log n)<2$. The Hebbian sum succeeds if $\liminf d^2/(n\log n)>8$ \cite[Prop.~1]{BKNLL26}. So one binding can be stored with order $d^2/\log d$ associations, while all bindings at once allow only order $d^{3/2}$ by \cref{thm:A}. For the older literature on correlation-matrix memories, starting with Kohonen \cite{Koh72}, see \cite[Sec.~1 and App.~J]{GHDPS26}.

Garg, Kleinberg and Peng \cite{GKP26} study a related capacity question for linear representations. They ask how many features $m$ a $d$-dimensional embedding can hold if a linear probe must recover every $k$-sparse combination to accuracy $\varepsilon$ in the sup norm, and they show that $d=O(k^2\log m)$ suffices and that $d=\Omega((k^2/\log k)\log(m/k))$ is necessary, for $\varepsilon$ in a suitable range. Their lower bound rests on Alon's rank bound for nearly diagonal matrices \cite{Alo03}. The present problem differs in two ways. The decoder is fixed by the Hebbian write, and every query superposes all $N$ stored values, so the worst case is over permutations rather than over sparse supports. Our identification upper bound also starts from a rank inequality, applied to Gram matrices of difference vectors, but the main step is a sign-flipping argument that has no counterpart in the sparse-recovery setting.

\subsection{Organization}
\Cref{sec:model} fixes the model and two identities. \Cref{sec:upper} proves \cref{thm:A}, \cref{sec:codes} proves \cref{thm:B}, and \cref{sec:planar} proves \cref{thm:C}. \Cref{sec:normalized} treats normalized margins, \cref{sec:radius} the common radius, and \cref{sec:exact} exact recall. \Cref{sec:computer} describes the finite computations that accompany the paper. \Cref{sec:open} lists open problems.

\section{Model and notation}\label{sec:model}

Throughout, $k_1,\dots,k_N\in\R^{d_k}$ are distinct unit keys and $v_1,\dots,v_N\in\R^{d_v}$ are distinct unit values, with $N\ge2$. We call the indices of keys \emph{slots} and the indices of values \emph{labels}. A binding is a permutation $\pi\in S_N$; it places label $\pi(j)$ in slot $j$. The Hebbian memory and its reads are
\[
 W_\pi=\sum_{j=1}^N v_{\pi(j)}k_j^{\top},\qquad
 y_i^\pi=W_\pi k_i=\sum_{j=1}^N G_{ij}v_{\pi(j)},
\]
where $G_{ij}=\ip{k_i}{k_j}$ is the key Gram matrix. We write $H_{ab}=\ip{v_a}{v_b}$ for the value Gram matrix, $\one$ for the all-ones vector, and $P=I-\one\one^{\top}/N$. For a read $y=y_i^\pi$ with target $a=\pi(i)$ and a competitor $b\ne a$ we call $\ip{y}{v_a-v_b}$ a \emph{score difference}. Since the values are unit vectors,
\begin{equation}\label{eq:dist}
 \|y-v_b\|^2-\|y-v_a\|^2=2\ip{y}{v_a-v_b}.
\end{equation}

\begin{definition}\label{def:criteria}
Let $y=y_i^\pi$ and $a=\pi(i)$. The configuration satisfies
\begin{enumerate}
\item \emph{identification} if $\ip{y}{v_a-v_b}>0$ for all $b\ne a$;
\item the \emph{raw margin} $\gamma>0$ if $\ip{y}{v_a-v_b}\ge\gamma$ for all $b\ne a$;
\item the \emph{normalized margin} $\gamma>0$ if $y\ne0$ and $\ip{y}{v_a-v_b}\ge\gamma\|y\|$ for all $b\ne a$;
\item the \emph{common radius} $\varepsilon>0$ if $\|y-v_a\|\le\varepsilon<\|y-v_b\|$ for all $b\ne a$;
\item the \emph{normalized common radius} $\varepsilon>0$ if the same holds with $y$ replaced by $\hat y=y/\|y\|$, where $\hat y=0$ if $y=0$;
\item \emph{exact recall after normalization} if $y=\lambda v_a$ for some $\lambda>0$,
\end{enumerate}
in each case for all bindings $\pi$ and all queries $i$. The \emph{capacity} for a criterion is the largest $N$ for which some configuration of $N$ distinct unit keys in $\R^{d_k}$ and $N$ distinct unit values in $\R^{d_v}$ satisfies it. A single association is always retrievable, so every capacity is at least one.
\end{definition}

We write $\Nid(d_k,d_v)$ for identification, $\Nid(d_k,d_v;\gamma)$ for the raw margin, $\Nnm(d_k,d_v;\gamma)$ for the normalized margin, and $C_d(\varepsilon)$ for the common radius when $d_k=d_v=d$. Criteria (1), (2) and (4) are those of \cite[Defs.~5--7 and Def.~56]{GHDPS26}; the raw margin of a configuration is their score gap $\gamma(K,V)$. By \eqref{eq:dist}, (4) implies (1), and so does (5), because $\ip{\hat y}{v_a-v_b}$ has the sign of $\ip{y}{v_a-v_b}$ and (5) forces $y\ne0$.

We shall also consider \emph{per-binding linear reads}: for each $\pi$ a matrix $A_\pi\in\R^{d_v\times d_k}$ is chosen after $\pi$, and the read at $k_i$ is $A_\pi k_i$. We write $\Nlin(d_k,d_v)$ for the identification capacity of this larger class. Clearly $\Nid\le\Nlin$, and $\Nlin\le\max\{83,3d_kd_v\}$ by \cite[Thm.~14]{GHDPS26}.

Two identities are used repeatedly. The first is the swap identity: if $\pi(i)=a$, $\pi(j)=b$ and $\pi'$ agrees with $\pi$ except that $\pi'(i)=b$ and $\pi'(j)=a$, then
\begin{equation}\label{eq:swap}
 W_\pi-W_{\pi'}=(v_a-v_b)(k_i-k_j)^{\top}.
\end{equation}
The second computes second moments over a uniform binding.

\begin{lemma}\label{lem:moments}
Let $\mu=N^{-1}\sum_bv_b$ and $\tau=1-\|\mu\|^2$. For every $c\in\R^N$ and a uniformly random $\pi\in S_N$,
\[
 \E\Bigl\|\sum_jc_jv_{\pi(j)}\Bigr\|^2=\|\mu\|^2\Bigl(\sum_jc_j\Bigr)^2+\frac{N\tau}{N-1}\,\|Pc\|^2 .
\]
Moreover, for $j\ne l$, $\E\ip{v_{\pi(j)}}{v_{\pi(l)}}=\|\mu\|^2-\tau/(N-1)$ and $\E\|v_{\pi(j)}-v_{\pi(l)}\|^2=2N\tau/(N-1)$.
\end{lemma}

\begin{proof}
For $j\ne l$ the pair $(\pi(j),\pi(l))$ is uniform over ordered pairs of distinct labels, so
\[
 \E\ip{v_{\pi(j)}}{v_{\pi(l)}}=\frac{\|N\mu\|^2-N}{N(N-1)}=\frac{N\|\mu\|^2-1}{N-1}=\|\mu\|^2-\frac{\tau}{N-1}.
\]
The last claim follows. Expanding the square and writing $\sum_jc_j^2=\|Pc\|^2+(\sum_jc_j)^2/N$,
\[
 \E\Bigl\|\sum_jc_jv_{\pi(j)}\Bigr\|^2
 =\sum_jc_j^2\Bigl(1-\|\mu\|^2+\frac{\tau}{N-1}\Bigr)+\Bigl(\sum_jc_j\Bigr)^2\Bigl(\|\mu\|^2-\frac{\tau}{N-1}\Bigr),
\]
and $1-\|\mu\|^2+\tau/(N-1)=N\tau/(N-1)$. Collecting the coefficient of $(\sum_jc_j)^2$ gives $\tau/(N-1)+\|\mu\|^2-\tau/(N-1)=\|\mu\|^2$.
\end{proof}

\section{The identification upper bound}\label{sec:upper}

We prove \cref{thm:A}. The proof has three steps. Four margins around a swap bound a single number $T$ that depends on the other labels. Flipping matched pairs of the other labels bounds a sum of products of correlations. A rank inequality supplies many large correlations.

\begin{lemma}[Four margins]\label{lem:four}
Fix slots $i\ne j$ and labels $a\ne b$. Put $u=k_i-k_j$, $v=v_a-v_b$, $D=\|u\|^2$ and $E=\|v\|^2$. For a bijection $\psi$ from $[N]\setminus\{i,j\}$ to $[N]\setminus\{a,b\}$ put
\[
 T(\psi)=\sum_{l\ne i,j}\ip{u}{k_l}\ip{v}{v_{\psi(l)}} .
\]
If every binding is identified, then $|T(\psi)|<DE/2$ for every $\psi$. If the raw margin $\gamma$ holds, then $|T(\psi)|\le DE/2-2\gamma$.
\end{lemma}

\begin{proof}
Let $\pi$ extend $\psi$ by $\pi(i)=a$, $\pi(j)=b$, and let $\pi'$ extend it by $\pi'(i)=b$, $\pi'(j)=a$. Since $\ip{v}{v_a}=E/2=-\ip{v}{v_b}$ and $\ip{u}{k_i}=D/2=-\ip{u}{k_j}$,
\[
 v^{\top}W_\pi u=T(\psi)+\frac{DE}2,\qquad v^{\top}W_{\pi'}u=T(\psi)-\frac{DE}2 .
\]
On the other hand $v^{\top}W_\pi u=\ip{y_i^\pi}{v_a-v_b}+\ip{y_j^\pi}{v_b-v_a}$ is a sum of two score differences of $\pi$, and $-v^{\top}W_{\pi'}u=\ip{y_i^{\pi'}}{v_b-v_a}+\ip{y_j^{\pi'}}{v_a-v_b}$ is a sum of two score differences of $\pi'$. Each is positive, or at least $2\gamma$ under the raw margin.
\end{proof}

\begin{lemma}[Flips]\label{lem:flips}
In the setting of \cref{lem:four}, let $(l_p,h_p)$, $1\le p\le L$, be disjoint pairs of slots outside $\{i,j\}$, and let $(c_q,c_q')$, $1\le q\le L$, be disjoint pairs of labels outside $\{a,b\}$. Put $u_p=k_{l_p}-k_{h_p}$ and $w_q=v_{c_q}-v_{c'_q}$. If every binding is identified, then for every bijection $\sigma$ of $[L]$
\[
 \sum_{p=1}^L\bigl|\ip{u}{u_p}\bigr|\,\bigl|\ip{v}{w_{\sigma(p)}}\bigr|<DE ,
\]
and the right side may be replaced by $DE-4\gamma$ under the raw margin $\gamma$.
\end{lemma}

\begin{proof}
Fix any bijection between the unpaired slots and the unpaired labels outside $\{i,j\}$ and $\{a,b\}$. For signs $\epsilon\in\{-1,1\}^L$ let $\psi_\epsilon$ place $c_{\sigma(p)},c'_{\sigma(p)}$ in the slots $l_p,h_p$ if $\epsilon_p=1$ and in the slots $h_p,l_p$ if $\epsilon_p=-1$. The two placements of one pair contribute to $T$ amounts whose difference is
\[
 \bigl(\ip{u}{k_{l_p}}-\ip{u}{k_{h_p}}\bigr)\bigl(\ip{v}{v_{c_{\sigma(p)}}}-\ip{v}{v_{c'_{\sigma(p)}}}\bigr)=\ip{u}{u_p}\ip{v}{w_{\sigma(p)}} .
\]
Hence
\[
 T(\psi_\epsilon)=T_0+\frac12\sum_p\epsilon_p\ip{u}{u_p}\ip{v}{w_{\sigma(p)}}
\]
with $T_0$ independent of $\epsilon$. Choose $\epsilon_p$ equal to the sign of $\ip{u}{u_p}\ip{v}{w_{\sigma(p)}}$ and then its negative. The difference of the two values of $T$ is the sum in the statement, and by \cref{lem:four} it is less than $DE$, or at most $DE-4\gamma$.
\end{proof}

\begin{lemma}[Sorted lists]\label{lem:lists}
Let $a_1\ge\dots\ge a_L\ge0$ and $f_1\ge\dots\ge f_L\ge0$ have all entries at most one, and let $x,y>0$ with $\sum_ia_i^2\ge x$ and $\sum_if_i^2\ge y$. Put $Q=\sum_ia_if_i$ and $R=\max(x,y)$. Then
\[
 xy\le Q\sqrt L\,\min\bigl\{\sqrt x+\sqrt y,\ \sqrt R+Q/\sqrt R\bigr\}.
\]
\end{lemma}

\begin{proof}
The right side increases with $Q$, and multiplying a list by a factor in $(0,1]$ keeps it sorted with entries at most one and does not increase $Q$. So we may assume $\sum a_i^2=x$ and $\sum f_i^2=y$. For $i\le j$ we have $a_if_j\le f_j\le f_i$, hence $a_i^2f_j^2\le a_if_if_j$. For $i>j$ we have $a_if_j\le a_i\le a_j$, hence $a_i^2f_j^2\le a_ia_jf_j$. Summing,
\[
 xy=\sum_{i,j}a_i^2f_j^2\le\sum_ia_if_i\sum_jf_j+\sum_ja_jf_j\sum_ia_i=Q(\alpha+\beta),
\]
where $\alpha=\sum a_i$ and $\beta=\sum f_i$. By Cauchy--Schwarz $\alpha\le\sqrt{Lx}$ and $\beta\le\sqrt{Ly}$, which gives the first bound. By Chebyshev's sum inequality for similarly ordered sequences, $\alpha\beta\le LQ$. Write $\alpha=\sqrt L\,s_1$ and $\beta=\sqrt L\,t_1$, so that $s_1,t_1\le\sqrt R$ and $s_1t_1\le Q$. Let $m=\max(s_1,t_1)$. If $m\ge\sqrt Q$ then $s_1+t_1\le m+Q/m\le\sqrt R+Q/\sqrt R$, since $m\mapsto m+Q/m$ increases on $[\sqrt Q,\infty)$. If $m<\sqrt Q$ then $s_1+t_1<2\sqrt Q\le\sqrt R+Q/\sqrt R$. This gives the second bound.
\end{proof}

\begin{theorem}\label{thm:upper}
Suppose $N$ distinct unit keys in $\R^{d_k}$ and $N$ distinct unit values in $\R^{d_v}$ identify every binding. Let $M=\lfloor N/2\rfloor$, $L=M-1$,
\[
 x=\frac12\Bigl(\frac M{d_k}-1\Bigr),\qquad y=\frac12\Bigl(\frac M{d_v}-1\Bigr),\qquad R=\max(x,y).
\]
If $x,y>0$, then $xy<\sqrt L\,\min\{\sqrt x+\sqrt y,\ \sqrt R+1/\sqrt R\}$.
\end{theorem}

\begin{proof}
Pair the slots into $M$ disjoint pairs, leaving one slot unpaired if $N$ is odd, and let $u_1,\dots,u_M$ be the differences of the paired keys. They are nonzero. Let $\Gamma_{pq}=\ip{u_p}{u_q}/(\|u_p\|\|u_q\|)$. The matrix $\Gamma$ is positive semidefinite with unit diagonal and rank at most $d_k$, so $M^2=(\tr\Gamma)^2\le d_k\|\Gamma\|_F^2$ and
\[
 \sum_{p\ne q}\Gamma_{pq}^2\ge\frac{M^2}{d_k}-M=2Mx .
\]
Orient each edge $\{p,q\}$ of the complete graph on $[M]$ from the shorter to the longer of $u_p,u_q$, breaking ties arbitrarily. The outgoing sums $\sum_{q:p\to q}\Gamma_{pq}^2$ add up to $\frac12\sum_{p\ne q}\Gamma_{pq}^2\ge Mx$, so some pair $f$ has outgoing sum at least $x$. Do the same for the labels with differences $w_1,\dots,w_M$ and correlations $\Lambda$, and obtain a label pair $g$ with outgoing sum at least $y$.

Apply \cref{lem:flips} with $(i,j)$ the slots of $f$, $(a,b)$ the labels of $g$, $u=u_f$, $v=w_g$, and the remaining $L$ pairs on each side. If $f\to p$ then $\|u_p\|\ge\|u\|$ and
\[
 \frac{|\ip{u}{u_p}|}{D}=|\Gamma_{fp}|\frac{\|u_p\|}{\|u\|}\ge|\Gamma_{fp}|,
\]
and similarly $|\ip{v}{w_q}|/E\ge|\Lambda_{gq}|$ if $g\to q$. Let $a_1\ge\dots\ge a_L$ be the numbers $|\Gamma_{fp}|$ over $f\to p$, followed by zeros, and define $f_1\ge\dots\ge f_L$ in the same way from $g$. Choose $\sigma$ so that the slot pair carrying $a_t$ is matched to the label pair carrying $f_t$ whenever both are positive. \Cref{lem:flips}, divided by $DE$, gives $Q=\sum_ta_tf_t<1$. All $a_t,f_t$ are at most one, so \cref{lem:lists} applies, and $Q<1$ gives the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}]
Let $N=\Nid(d_k,d_v)$ and keep the notation of \cref{thm:upper}. If $M<2B$ then $N\le2M+1\le4B-1<32B\sqrt s+1$. If $M\ge2B$ then $M/d\ge2$ for both widths, so $x\ge M/(4d_k)$ and $y\ge M/(4d_v)$. Then $\min(x,y)\ge M/(4B)$ and $R\ge M/(4s)$, and \cref{thm:upper} with $\sqrt x+\sqrt y\le2\sqrt R$ gives $\min(x,y)\sqrt R<2\sqrt L<2\sqrt M$. Hence
\[
 \frac{M}{4B}\sqrt{\frac{M}{4s}}<2\sqrt M,\qquad M<16B\sqrt s,
\]
and $N\le2M+1<32B\sqrt s+1$.

For the limit, suppose $N\ge cB\sqrt s$ along a sequence with $s\to\infty$, where $c>0$. Then $M/B\ge(c\sqrt s-1)/2\to\infty$, so $x,y\to\infty$, $\min(x,y)=(1+o(1))M/(2B)$ and $R=(1+o(1))M/(2s)$. The second bound of \cref{thm:upper} gives $\min(x,y)\sqrt R<\sqrt L(1+1/R)$, that is,
\[
 \frac{M}{2B}\sqrt{\frac{M}{2s}}\le(1+o(1))\sqrt M,\qquad M\le(1+o(1))\,2\sqrt2\,B\sqrt s .
\]
Thus $N\le2M+1\le(1+o(1))4\sqrt2\,B\sqrt s$.

Now assume the raw margin $\gamma\in(0,1)$ and put $\xi=N^{-1/2}$. Pair keys greedily: while two unpaired keys have inner product at least $-\xi$, pair them. When this stops, the $n_0$ remaining keys have pairwise inner products below $-\xi$, so $0\le\|\sum k\|^2<n_0-n_0(n_0-1)\xi$ and $n_0<1+1/\xi$. Do the same for the values, and keep $M'$ pairs on each side, where $M'\ge(N-1-\sqrt N)/2$. The unpaired slots and labels are fixed in the flip argument, which only needs the paired ones. Every pair difference has squared length at most $2(1+\xi)$, so $DE\le4(1+\xi)^2$ in \cref{lem:flips}, and the right side $DE-4\gamma$ gives
\[
 Q\le1-\frac{4\gamma}{DE}\le1-\frac{\gamma}{(1+\xi)^2}.
\]
The proof of \cref{thm:upper}, run with $M'$ in place of $M$ and with this $Q$ in \cref{lem:lists}, gives $\min(x',y')R'\le Q\sqrt{L'}\,(\sqrt{R'}+1/\sqrt{R'})$, where $x',y',R',L'$ are formed from $M'$. Since $M'=(1+o(1))N/2$ and $Q\le1-\gamma+o(1)$, the computation above yields $M'\le(1+o(1))2\sqrt2(1-\gamma)B\sqrt s$ and hence $\limsup N/(B\sqrt s)\le4\sqrt2(1-\gamma)$.
\end{proof}

\begin{remark}
The proof uses the Hebbian form only in \cref{lem:four}, through the swap identity \eqref{eq:swap}. For per-binding linear reads $A_\pi k_i$ the two maps $A_\pi$ and $A_{\pi'}$ are unrelated and the argument does not apply. \Cref{sec:planar} shows that in the plane both classes nevertheless have the same capacity.
\end{remark}

\section{Explicit codes}\label{sec:codes}

We use two families of unit vectors. Both have nonnegative inner products.

\emph{Affine words.} Let $Q$ be a prime power, $2\le r\le Q$, and fix distinct $t_1,\dots,t_r\in\F_Q$. For a set $S\subseteq\F_Q$ of $\ell$ slopes, and for all $\lambda\in S$ and $\beta\in\F_Q$, let $\alpha_{\lambda\beta}\in\R^{r\times Q}$ have entry $r^{-1/2}$ in position $(h,z)$ if $z=\lambda t_h+\beta$ and $0$ otherwise. These are $\ell Q$ unit vectors in $\R^{rQ}$. Two distinct lines meet in at most one point, so distinct words have inner product $0$ or $1/r$. Fix a word and a point $t_h$. For each of the other $\ell-1$ slopes exactly one intercept gives a line through the same point above $t_h$, and lines with the same slope never meet. Hence every row of the Gram matrix has off-diagonal sum exactly $\ell-1$.

\emph{Polynomial words} \cite{DeV07}. Let $q$ be a prime power and $1\le D<q$. For a polynomial $\phi$ over $\F_q$ of degree at most $D$, let $\rho_\phi\in\R^{q\times q}$ have entry $q^{-1/2}$ in position $(t,\phi(t))$ and $0$ elsewhere. These are unit vectors in $\R^{q^2}$, and there are $q^{D+1}$ of them. Distinct polynomials agree in at most $D$ points, so distinct words have inner products in $[0,D/q]$.

\begin{lemma}\label{lem:gap}
Suppose every off-diagonal key correlation lies in $[0,g]$ and every off-diagonal value correlation lies in $[0,h]$. Let $S_k$ and $S_v$ be the largest off-diagonal row sums of $G$ and $H$. Then every score difference is at least
\[
 (1-g)(1-h)-\min\{hS_k,\ gS_v\}.
\]
\end{lemma}

\begin{proof}
Let $a=\pi(i)$ and $b=\pi(j)$ with $j\ne i$. Then
\[
 \ip{y_i^\pi}{v_a-v_b}=(1-G_{ij})(1-H_{ab})+\sum_{l\ne i,j}G_{il}\bigl(H_{\pi(l)a}-H_{\pi(l)b}\bigr).
\]
The first term is at least $(1-g)(1-h)$. Each summand is at least
\[
 -G_{il}\bigl(H_{\pi(l)b}-H_{\pi(l)a}\bigr)^+ ,
\]
which is at least $-hG_{il}$ and at least $-gH_{\pi(l)b}$, because $H_{\pi(l)a}\ge0$. Summing over $l$ gives the two bounds.
\end{proof}

\Cref{lem:gap} sharpens the uniform identification criterion \cite[Lemma~10]{GHDPS26} when all correlations are nonnegative. In the present notation that criterion gives the lower bound $(1-g)(1-h)-2hL$ for correlations of arbitrary sign, where $L$ is the largest absolute off-diagonal row sum of $G$. For nonnegative correlations $L=S_k$, and \cref{lem:gap} removes the factor $2$ and adds the alternative term $gS_v$.

\begin{theorem}\label{thm:codes}
Let $r\ge2$, $\ell\ge1$ and $1\le D<q$, and let $Q\ge\max(r,\ell)$ and $q$ be prime powers with $\ell Q\le q^{D+1}$. Take $N=\ell Q$ affine words in $\R^{rQ}$ and $N$ distinct polynomial words in $\R^{q^2}$. With either family as keys and the other as values, every binding is identified with all score differences at least
\[
 \Bigl(1-\frac1r\Bigr)\Bigl(1-\frac Dq\Bigr)-(\ell-1)\frac Dq .
\]
\end{theorem}

\begin{proof}
With affine keys, \cref{lem:gap} applies with $g=1/r$, $h=D/q$ and $S_k=\ell-1$. With affine values it applies with $g=D/q$, $h=1/r$ and $S_v=\ell-1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
Put the affine words on the side of width $B$ and the polynomial words on the side of width $s$, and pad with zero coordinates. Let $\eta>0$. By the prime number theorem \cite[pp.~278--303]{Apo76} there are, for all large $s$, primes $Q\in((1-\eta)B/r,B/r]$ and $q\in((1-\eta)\sqrt s,\sqrt s]$. Let $\ell$ be the largest integer with $(1-1/r)(1-D/q)-(\ell-1)D/q>\gamma$ if $\gamma=0$, or $\ge\gamma$ if $\gamma>0$. Then $\ell\ge q(1-1/r-\gamma)/D-2$, and $\ell\le q\le\sqrt s\le Q$ for large $s$. Also $\ell Q\le q\,B/r\le q^{D+1}$ for large $s$, because $B\le s^{D/2}$ and $q^D\ge(1-\eta)^Ds^{D/2}\ge s^{D/2}/r$ for small $\eta$. By \cref{thm:codes},
\begin{align*}
 N=\ell Q&\ge\Bigl(\frac{q(1-1/r-\gamma)}{D}-2\Bigr)(1-\eta)\frac Br\\
 &\ge(1-\eta)^2(1-o(1))\frac{1-1/r-\gamma}{rD}B\sqrt s .
\end{align*}
Let $\eta\to0$. For equal widths take $r=D=2$ and $\gamma=0$.
\end{proof}

\begin{example}\label{ex:1437}
Take $r=2$, $Q=479$, $\ell=3$, $q=31$ and $D=2$. This gives $N=1437$ affine words in $\R^{958}$ and $1437$ polynomial words in $\R^{961}$. \Cref{thm:codes} guarantees score differences of at least $21/62$ in both orientations. An exact computation (\cref{sec:computer}) shows that the smallest score difference over all bindings is $23/62$ with affine keys and $25/62$ with polynomial keys. So $1437$ associations are identified with key and value widths $958$ and $961$, in either order, with a margin of at least $21/62$.
\end{example}

The worst binding can be computed exactly without enumerating $S_N$, because the score difference is linear in the placement of the other labels. This is the rearrangement oracle of \cite[App.~A.1, Lemma~38 and Thm.~39]{GHDPS26}; see \cite[Remark~40(i)]{GHDPS26} for general coefficient matrices. We use it in the following form. Fix the query $i$, the slot $j$ of the competitor and the labels $a=\pi(i)$ and $b=\pi(j)$. By the formula in the proof of \cref{lem:gap} and the rearrangement inequality \cite[Thm.~368]{HLP52}, the minimum of the score difference over the placements of the other labels is attained by pairing the entries $G_{il}$, $l\notin\{i,j\}$, in decreasing order with the differences $H_{ca}-H_{cb}$, $c\notin\{a,b\}$, in increasing order.

\section{The planar case}\label{sec:planar}

We prove \cref{thm:C}. The lower bound is part of \cite[Thm.~47]{GHDPS26}; we include the short argument. Write $\Nlin$ for the capacity of per-binding linear reads.

\begin{lemma}\label{lem:simplex}
For $n\ge2$ let $e_1,\dots,e_n$ be unit vectors with $\ip{e_a}{e_b}=-1/(n-1)$ for $a\ne b$; they exist in $\R^{n-1}$ and sum to zero. If the values are such a simplex, then for any distinct keys every score difference equals $\frac n{n-1}(1-G_{ij})>0$, where $j$ is the slot of the competitor. If the keys are such a simplex and the values sum to zero, then $y_i^\pi=\frac n{n-1}v_{\pi(i)}$.
\end{lemma}

\begin{proof}
With simplex values, $H_{ca}-H_{cb}=\frac n{n-1}(\delta_{ca}-\delta_{cb})$, so only the slots $i$ and $j$ contribute. With simplex keys, $y_i^\pi=v_{\pi(i)}-\frac1{n-1}\sum_{l\ne i}v_{\pi(l)}=\frac n{n-1}v_{\pi(i)}$.
\end{proof}

The identities for the simplex are \cite[Lemma~29]{GHDPS26}, and the second statement of \cref{lem:simplex} is \cite[Example~30]{GHDPS26}.

If $d_k=2\le d_v$, take $N=d_v+1$ simplex values and any $N$ distinct planar keys. If $d_v=2\le d_k$, take $N=d_k+1$ simplex keys and the vertices of a regular $N$-gon centred at the origin as values. In both cases every binding is identified, so $\Nid\ge\max(d_k,d_v)+1$.

For the upper bound let $N\ge\max(d_k,d_v)+2$ and fix per-binding matrices $A_\pi$. We find a binding that $A_\pi$ cannot identify.

\begin{proposition}[Planar keys]\label{prop:planarkeys}
If $d_k=2$ and $N\ge d_v+2$, then some binding is not identified by any linear read.
\end{proposition}

\begin{proof}
If $d_v=1$ there are at most two distinct unit values, so no configuration has $N\ge3$ and the statement is empty. Let $d_v\ge2$, so that $N\ge4$. Since $N\ge d_v+2$, the values are affinely dependent: there is $w\ne0$ with $\sum_aw_av_a=0$ and $\sum_aw_a=0$. Let $J_+=\{a:w_a>0\}$ and $J_-=\{a:w_a<0\}$; both are nonempty. List the keys in counterclockwise order of angle. Let $\pi$ place the labels of $J_+$ on consecutive keys in this cyclic order, then the labels of $J_-$ on the following keys, then the remaining labels.

Suppose $A=A_\pi$ identifies $\pi$, and put $q_c=A^{\top}v_c\in\R^2$. Identification at slot $i$ reads $\ip{k_i}{q_{\pi(i)}-q_b}>0$ for all $b\ne\pi(i)$. So the linear functional $\ip{k_i}{\cdot}$ has the unique maximizer $q_{\pi(i)}$ on $\{q_1,\dots,q_N\}$. Thus the $q_c$ are distinct, each is a vertex of the polygon $\Pi=\conv\{q_c\}$, and no three are collinear, since the middle point of three collinear points is never a unique maximizer. As $N\ge4$, $\Pi$ has nonempty interior. For a convex polygon with vertices $z_1,\dots,z_N$ in counterclockwise order, the unit directions that expose $z_t$ uniquely form an open arc between the outer normals of its two edges, and these arcs are disjoint and occur counterclockwise in the order $t=1,\dots,N$. Each arc contains exactly one key. Hence the counterclockwise order of the vertices $q_c$ agrees with the counterclockwise order of the keys that carry the labels $c$. In particular the vertices with labels in $J_+$ form a contiguous run $z_1,\dots,z_p$, and those with labels in $J_-$ lie in the complementary run $z_{p+1},\dots,z_N$.

Let $x$ and $x'$ be interior points of the edges $[z_p,z_{p+1}]$ and $[z_N,z_1]$, and let $\lambda$ be the line through them. If $\lambda$ supported $\Pi$, then $\lambda\cap\Pi$ would be a single edge containing $x$ and $x'$. This is impossible, since $x$ and $x'$ are interior points of two different edges. So the open segment $(x,x')$ lies in the interior of $\Pi$ and $\lambda\cap\Pi=[x,x']$. The boundary of $\Pi$ minus $\{x,x'\}$ consists of two open arcs that do not meet $\lambda$. They lie in opposite open half-planes, because otherwise $\lambda$ would support $\Pi$. One arc contains $z_1,\dots,z_p$ and the other contains $z_{p+1},\dots,z_N$. So $\lambda$ strictly separates $\conv\{q_c:c\in J_+\}$ from $\conv\{q_c:c\in J_-\}$.

But $\sum_cw_cq_c=A^{\top}\sum_cw_cv_c=0$ and $\sum_{c\in J_+}w_c=\sum_{c\in J_-}|w_c|=:\Omega>0$, so
\[
 \frac1\Omega\sum_{c\in J_+}w_cq_c=\frac1\Omega\sum_{c\in J_-}|w_c|\,q_c
\]
is a point of both convex hulls. This contradiction proves the proposition.
\end{proof}

\begin{proposition}[Planar values]\label{prop:planarvalues}
If $d_v=2$ and $N\ge d_k+2$, then some binding is not identified by any linear read.
\end{proposition}

\begin{proof}
If $d_k=1$ there are at most two distinct unit keys, so no configuration has $N\ge3$ and the statement is empty. Let $d_k\ge2$, so that $N\ge4$, and let $m=\lfloor N/2\rfloor$.

\emph{A balanced dependence among the keys.} The space $\{w\in\R^N:\sum_iw_ik_i=0\}$ has dimension at least $N-d_k\ge2$. Take independent $\beta,\beta'$ in it and put $c_l=(\beta_l,\beta'_l)\in\R^2$ and $w(\theta)=\cos\theta\,\beta+\sin\theta\,\beta'$, so $w_l(\theta)=\ip{c_l}{(\cos\theta,\sin\theta)}$. Let $n_\pm(\theta)$ be the numbers of positive and negative entries of $w(\theta)$, and $z_0$ the number of $l$ with $c_l=0$. Call $\theta$ critical if some $c_l\ne0$ is orthogonal to $(\cos\theta,\sin\theta)$. Off critical angles $n_++n_-=N-z_0$, and the difference $n_+-n_-$ is constant between critical angles and changes sign under $\theta\mapsto\theta+\pi$. If $n_+=n_-$ at some noncritical $\theta$, move $\theta$ to the next critical angle; this does not increase $n_+$ or $n_-$, so both are at most $N/2$. Otherwise $n_+-n_-$ changes from negative to positive at some critical $\theta^*$. The entries that are positive at $\theta^*$ are positive just before $\theta^*$, where fewer than $N/2$ entries are positive; similarly for the negative entries just after $\theta^*$. In both cases we obtain $w=w(\theta)\ne0$ with $\sum_iw_ik_i=0$, at most $m$ positive entries, at most $m$ negative entries, and at least one zero entry.

\emph{Decision sectors.} Let the values have angles $\phi_1<\dots<\phi_N$ in cyclic order, and let $\beta_t$ be the midpoint of the arc from $\phi_t$ to $\phi_{t+1}$ (indices mod $N$). For a nonzero $y\in\R^2$ of angle $\psi$, $\ip{y}{v_c}=\|y\|\cos\delta(\psi,\phi_c)$, where $\delta$ is the angular distance. A point of the arc from $\phi_t$ to $\phi_{t+1}$ is nearer to one of these two values than to any other value. Hence $\ip{y}{v_t-v_b}>0$ for all $b\ne t$ exactly when $\psi$ lies in the open arc $S_t=(\beta_{t-1},\beta_t)$. The sectors $S_1,\dots,S_N$ are disjoint and their closures cover the circle.

\emph{A balanced diameter.} For each $t$ let $n_t$ be the number of boundary points $\beta_{t'}$, $t'\ne t$, in the half-open arc $(\beta_t,\beta_t+\pi]$. Passing from $\beta_t$ to the next boundary point $\beta_{t+1}$ loses at most the point $\beta_{t+1}$, so $n_{t+1}\ge n_t-1$. A pair of boundary points is counted once in $\sum_tn_t$, or twice if the points are antipodal. Hence the average of the $n_t$ is $(N-1)/2+A'/N$, where $A'\le N/2$ is the number of antipodal pairs. So $\max_tn_t\ge m$ and $\min_tn_t\le m$. Since the sequence decreases by at most one per step around the cycle, some $n_{t_0}=m$.

Let $\lambda$ be the line through $\beta_{t_0}$ and $\beta_{t_0}+\pi$. The open half-circle $(\beta_{t_0},\beta_{t_0}+\pi)$ contains $m$ whole sectors. The other open half-circle contains $N-m$ whole sectors if $\beta_{t_0}+\pi$ is a boundary point, and otherwise $N-m-1$ whole sectors and one sector cut by $\lambda$. We have $m\le N-m-1$ unless $N$ is even and a sector is cut. In that case the sides contain $m$ and $m-1$ whole sectors. Since $w$ has a zero entry, its numbers of positive and negative entries add up to at most $2m-1$, so one of them is at most $m-1$. Replacing $w$ by $-w$ if necessary, we may therefore choose a unit normal $e$ of $\lambda$ such that the side $\{\ip{e}{\cdot}>0\}$ contains at least as many whole sectors as $w$ has positive entries, and the side $\{\ip{e}{\cdot}<0\}$ contains at least as many whole sectors as $w$ has negative entries.

\emph{The binding.} Let $\pi$ place, on the keys with $w_i>0$, labels whose sectors lie in $\{\ip{e}{\cdot}>0\}$, on the keys with $w_i<0$ labels whose sectors lie in $\{\ip{e}{\cdot}<0\}$, and the remaining labels on the remaining keys. If $A_\pi$ identified $\pi$, each $y_i=A_\pi k_i$ would be nonzero with angle in $S_{\pi(i)}$, so $\ip{e}{y_i}$ would have the sign of $w_i$ whenever $w_i\ne0$. Then
\[
 0=\Bigl\langle e,A_\pi\sum_iw_ik_i\Bigr\rangle=\sum_iw_i\ip{e}{y_i}>0,
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}]
The constructions above give $\Nid\ge\max(d_k,d_v)+1$, and \cref{prop:planarkeys,prop:planarvalues} give $\Nlin\le\max(d_k,d_v)+1$ when $\min(d_k,d_v)=2$. Since $\Nid\le\Nlin$, both equal $\max(d_k,d_v)+1$.
\end{proof}

\section{Normalized margins}\label{sec:normalized}

The upper bound of this section holds for every read of the form $y_i^\pi=\sum_jC_{ij}v_{\pi(j)}$ with a matrix $C\in\R^{N\times N}$ fixed before the binding. The Hebbian read is the case $C=G$.

\begin{theorem}\label{thm:rankgap}
Let $C\in\R^{N\times N}$ and suppose that the reads $y_i^\pi=\sum_jC_{ij}v_{\pi(j)}$ satisfy the normalized margin $\gamma>0$ for all $\pi$ and $i$. If $t=\gamma\sqrt N>\sqrt8$, then
\[
 \Bigl(1-\frac1N\Bigr)^2t\bigl(t-\sqrt8\bigr)\le\rank(CP)\Bigl(1+\frac{32}{t^2}\Bigr).
\]
\end{theorem}

\begin{proof}
Let $\mu$ and $\tau$ be as in \cref{lem:moments}. Since $\gamma\le\ip{\hat y}{v_a-v_b}\le\|v_a-v_b\|$ for every pair of labels, $2N^2\tau=\sum_{a,b}\|v_a-v_b\|^2\ge N(N-1)\gamma^2$, so
\begin{equation}\label{eq:tau}
 \tau\ge\frac{(N-1)\gamma^2}{2N}.
\end{equation}

\emph{Rescaling a row.} Fix $i$. Let $\pi(i)=a$, $\pi(j)=b$ with $j\ne i$, and let $\pi'$ swap the labels of slots $i$ and $j$. Then $y_i^\pi-y_i^{\pi'}=d_j(v_a-v_b)$ with $d_j=C_{ii}-C_{ij}$. Adding the criterion for $\pi$ against $b$ and for $\pi'$ against $a$ gives
\begin{equation}\label{eq:dj}
 \gamma\bigl(\|y_i^\pi\|+\|y_i^{\pi'}\|\bigr)\le d_j\|v_a-v_b\|^2\le4d_j .
\end{equation}
So all $d_j$ are positive. Dividing row $i$ of $C$ by the mean of the $d_j$ changes neither the criterion at the query $i$ nor $\rank(CP)$. We assume from now on that every row has been rescaled in this way, so that the numbers $d_j$, $j\ne i$, have mean one. Some $d_j$ is then at most one, and \eqref{eq:dj} gives $\gamma\|y_i^\pi\|\le4$ for every $\pi$.

Let $c$ be row $i$ and $\rho=\sum_{j\ne i}(d_j-1)^2$. A direct computation gives $(Pc)_i=(N-1)/N$ and
\[
 \|Pc\|^2=\frac{N-1}N+\rho .
\]
Let $S=\E\|y_i^\pi\|^2$ for uniform $\pi$. By \cref{lem:moments},
\begin{equation}\label{eq:S}
 S\ge\frac{N\tau}{N-1}\|Pc\|^2 ,
\end{equation}
and, using $\E\ip{v_{\pi(j)}}{v_{\pi(i)}-\mu}=-\tau/(N-1)$ for $j\ne i$, also $\E\ip{y_i^\pi}{v_{\pi(i)}-\mu}=\tau(c_i-\frac1{N-1}\sum_{j\ne i}c_j)=\tau$. Summing the criterion over all competitors gives $N\ip{y}{v_a-\mu}\ge(N-1)\gamma\|y\|$. Hence
\begin{equation}\label{eq:meanR}
 \gamma\Bigl(1-\frac1N\Bigr)\E\|y_i^\pi\|\le\tau .
\end{equation}

\emph{Coupling all targets.} Fix $\pi$ and let $a=\pi(i)$. For each label $b$ let $\pi_b=\pi$ if $b=a$, and otherwise let $\pi_b$ swap the labels of the slots $i$ and $\pi^{-1}(b)$. By the swap computation,
\[
 Y_b:=y_i^{\pi_b}=z+v_b+e_b,\qquad z=y_i^\pi-v_a,
\]
where $e_a=0$ and $e_b=(d_j-1)(v_b-v_a)$ if $b=\pi(j)$ with $j\ne i$.
Put $R_b=\|Y_b\|$, and write bars for averages over $b\in[N]$. If $\pi$ is uniform and $b$ is uniform and independent, then $\pi_b$ is uniform, since for each fixed $j$ the map $\pi\mapsto\pi\circ(i\,j)$ is a bijection of $S_N$. Thus $\E\bar R=\E\|y_i^\pi\|$ and $\E\overline{R^2}=S$. By \cref{lem:moments} and \eqref{eq:S},
\begin{equation}\label{eq:err}
 \E\overline{\|e\|^2}=\frac1N\sum_{j\ne i}(d_j-1)^2\,\E\|v_{\pi(j)}-v_{\pi(i)}\|^2=\frac{2\tau\rho}{N-1}\le\frac{2S}N .
\end{equation}

\emph{A weighted comparison.} The read $Y_b$ has target $b$, so $\ip{Y_b}{v_b-v_l}\ge\gamma R_b$ for $l\ne b$. Multiply by $R_bR_l$, sum over $b\ne l$ and divide by $N^2$. The left side becomes $\gamma(\overline{R^2}\,\bar R-\overline{R^3}/N)$. On the right, the terms with $z$ cancel by antisymmetry, the terms with $v_b$ give $\bar R^2-\|\overline{Rv}\|^2\le\bar R^2$, and the terms with $e_b$ are at most $2\bar R\,\overline{R\|e\|}$. Hence
\[
 \gamma\Bigl(\overline{R^2}\,\bar R-\frac{\overline{R^3}}N\Bigr)\le\bar R^2+2\bar R\,\overline{R\|e\|}.
\]
All reads are nonzero, so $\bar R>0$. Divide by $\bar R$ and use $R_b\le4/\gamma$, which gives $\overline{R^3}\le16\bar R/\gamma^2$. Taking expectations, using \eqref{eq:meanR}, Cauchy--Schwarz and \eqref{eq:err},
\[
 \gamma S\le\frac{N\tau}{(N-1)\gamma}+2\sqrt{S}\sqrt{\frac{2S}N}+\frac{16}{N\gamma}.
\]
Since $\gamma>\sqrt{8/N}$, \eqref{eq:S} and \eqref{eq:tau} give
\[
 \gamma\Bigl(\gamma-\sqrt{\frac8N}\Bigr)\|Pc\|^2\le1+\frac{16(N-1)}{N^2\tau}\le1+\frac{32}{N\gamma^2}.
\]
Since $\gamma(\gamma-\sqrt{8/N})=t(t-\sqrt8)/N$ and $32/(N\gamma^2)=32/t^2$, this reads $\|Pc\|^2\le N(1+32/t^2)/(t(t-\sqrt8))$.

\emph{Summing rows.} The rescaled matrix has $(CP)_{ii}=(N-1)/N$ for all $i$, so $\tr(CP)=N-1$. Since $|\tr X|\le\sum\sigma_t(X)\le\sqrt{\rank X}\,\|X\|_F$,
\[
 (N-1)^2\le\rank(CP)\,\|CP\|_F^2\le\rank(CP)\,\frac{N^2(1+32/t^2)}{t(t-\sqrt8)} ,
\]
which is the claim.
\end{proof}

\begin{corollary}\label{cor:nm}
For $0<\gamma\le1$, $\Nnm(d_k,d_v;\gamma)\le(\sqrt{d_k+36}+\sqrt2)^2/\gamma^2$.
\end{corollary}

\begin{proof}
Here $C=G$ and $\rank(GP)\le d_k$. Suppose $t=\gamma\sqrt N>\sqrt2+\sqrt{d_k+36}$. Then $t>\sqrt8$, and $N\ge t^2>d_k$ because $\gamma\le1$. For every $t>0$,
\[
 \Bigl(1-\frac2{t^2}\Bigr)t(t-\sqrt8)=t^2-\sqrt8\,t-2+\frac{2\sqrt8}t=(t-\sqrt2)^2-4+\frac{2\sqrt8}t .
\]
\Cref{thm:rankgap} and $(1-1/N)^2\ge1-2/N\ge1-2/t^2$ therefore give
\[
 (t-\sqrt2)^2-4<\Bigl(1-\frac2{t^2}\Bigr)t(t-\sqrt8)\le d_k\Bigl(1+\frac{32}{t^2}\Bigr)<d_k+32,
\]
contradicting $(t-\sqrt2)^2>d_k+36$.
\end{proof}

\begin{remark}\label{rem:nmsharp}
\Cref{thm:rankgap} is close to sharp, and so is \cref{cor:nm} at $\gamma=1$. Two regular simplices of $N$ points satisfy the normalized margin $\gamma=N/(N-1)$ by \cref{lem:simplex}, with $\rank(GP)=N-1$. For them the ratio of the left side to the right side of \cref{thm:rankgap} is about $0.88$ at $N=10^3$ and about $0.99$ at $N=10^5$, and it tends to one. At $\gamma=1$ and $d_k=d_v=d$ these simplices give $N=d+1$, while \cref{cor:nm} gives $N\le d+38+2\sqrt2\sqrt{d+36}$. So $\Nnm(d,d;1)=d+O(\sqrt d)$.
\end{remark}

\begin{proposition}\label{prop:nmlower}
There are absolute $c>0$ and $d_0$ such that $\Nnm(d,d;\gamma)\ge c\,d\min\{\sqrt d,\gamma^{-2}\}$ for all $d\ge d_0$ and $0<\gamma\le1$.
\end{proposition}

\begin{proof}
By Bertrand's postulate \cite[Thm.~418]{HW08} there are primes $Q$ and $q$ with $d/4<Q\le d/2$ and $\sqrt d/2<q\le\sqrt d$. Let $d_0$ be large enough that $q\ge64$. Let $\ell=\lfloor\min\{q/32,1/(18\gamma^2)\}\rfloor$.

If $\ell\ge1$, take $\ell Q$ affine words with $r=2$ as keys and as many polynomial words with $D=2$ as values; this is possible since $\ell\le Q$ and $\ell Q<(q/32)\cdot2q^2<q^3$. Each key row has $2(\ell-1)$ off-diagonal entries equal to $1/2$ and the others zero, so its sum is $\ell$. By \cref{thm:codes} every score difference is at least $\frac12(1-\frac2q)-\frac{2(\ell-1)}q\ge\frac12-\frac1q-\frac1{16}\ge\frac13$. Since the value correlations lie in $[0,2/q]$,
\[
 \|y_i^\pi\|^2\le\sum_jG_{ij}^2+\frac2q\Bigl(\sum_jG_{ij}\Bigr)^2=1+\frac{\ell-1}2+\frac{2\ell^2}q\le2\ell .
\]
So the normalized margin is at least $1/(3\sqrt{2\ell})\ge\gamma$, and $N=\ell Q\ge\frac12\min\{q/32,1/(18\gamma^2)\}\,d/4$.

If $\ell=0$ then $\gamma^2>1/18$. Take two regular simplices of $d+1$ points. By \cref{lem:simplex} the read is a positive multiple of its target, so the normalized margin is $\ip{v_a}{v_a-v_b}=1+1/d\ge\gamma$, and $N=d+1\ge d\gamma^{-2}/18$.
\end{proof}

\begin{proof}[Proof of \cref{thm:D}]
The bound is \cref{cor:nm}. For equal widths, the normalized margin implies identification, so \cref{thm:A} gives $N<32d^{3/2}+1$. Together with \cref{cor:nm} this gives the upper order $d\min\{\sqrt d,\gamma^{-2}\}$, and \cref{prop:nmlower} gives the lower one.
\end{proof}

\section{Reconstruction within a common radius}\label{sec:radius}

In this section $d_k=d_v=d$ unless stated otherwise. Recall that $b_d=(d/\log d)^{1/3}$ and $\Delta=1-\varepsilon^2$. \Cref{thm:E} follows from \cref{thm:A}, from the fact that the common radius implies identification, and from the four propositions \ref{prop:baseline}, \ref{prop:nearone}, \ref{prop:radiusupper} and \ref{prop:normalizedradius} below.

\subsection{Lower bounds}\label{sec:radiuslower}

\begin{lemma}[Lift]\label{lem:lift}
Suppose $\sum_ik_i=0$, and put $\bar v=N^{-1}\sum_bv_b$. For $0<\alpha<1$ and $0\le c<1$ put
\[
 k_i'=\bigl(\sqrt{1-\alpha},\sqrt\alpha\,k_i\bigr),\qquad v_b'=\bigl(c,\sqrt{1-c^2}\,v_b\bigr),\qquad S=N(1-\alpha).
\]
These are distinct unit vectors, and for every $\pi$, $i$ and $b$, with $y=y_i^\pi$ the original read,
\begin{align*}
 y_i'^{\pi}&=\bigl(cS,\sqrt{1-c^2}\,(S\bar v+\alpha y)\bigr),\\
 \|y_i'^{\pi}-v_b'\|^2&=c^2(S-1)^2+(1-c^2)\|S\bar v+\alpha y-v_b\|^2 .
\end{align*}
In particular, if $\sum_bv_b=0$, then $\|y_i'^{\pi}-v_b'\|^2=c^2(S-1)^2+(1-c^2)\|\alpha y-v_b\|^2$.
\end{lemma}

\begin{proof}
The new keys are distinct because the $k_i$ are, and the new values are distinct because the $v_b$ are and $c<1$. The new Gram entries are $1-\alpha+\alpha G_{ij}$. Since $\sum_jG_{ij}=\ip{k_i}{\sum_jk_j}=0$, the row sums are $S$, and $\sum_j(1-\alpha+\alpha G_{ij})v_{\pi(j)}=(1-\alpha)\sum_bv_b+\alpha y=S\bar v+\alpha y$. The distance formula follows.
\end{proof}

For $\alpha=1-1/N$, so that $S=1$, \cref{lem:lift} is the lift of \cite[Lemma~12]{GHDPS26}, written there with $\tau=\sqrt{1-c^2}$. The free parameter $\alpha$ and the case of centred values are used in \cref{prop:nearone,prop:normalizedradius}.

\emph{Root blocks.} For $r\ge2$ the \emph{root block} $\mathcal R_r$ consists of the $r(r-1)$ unit vectors $(e_j-e_l)/\sqrt2$, $j\ne l\in[r]$, in the $(r-1)$-dimensional space of vectors in $\R^r$ with zero sum. Its Gram matrix has, in each row, the diagonal entry $1$, one entry $-1$, $4(r-2)$ entries $\pm\frac12$ and zeros. So every row has $4r-6$ nonzero entries, squared norm $r$, absolute sum $2r-2$ and largest off-diagonal entry at most $\frac12$, and the block sums to zero. Copies of $\mathcal R_r$ in $n$ mutually orthogonal $(r-1)$-dimensional subspaces give $nr(r-1)$ distinct unit vectors with zero sum, whose Gram matrix has the same row properties. These facts are \cite[Def.~15, Lemma~16, Prop.~17]{GHDPS26}.

The first lower bound uses the construction in the proof of \cite[Thm.~35]{GHDPS26}: root-block keys, and the columns of a random sign matrix as values. We need it for all radii at once, so we give the proof. A \emph{random sign matrix} $F\in\R^{m\times N}$ has independent entries, each equal to $m^{-1/2}$ or $-m^{-1/2}$ with probability $\frac12$. Its columns are unit vectors. The following estimate goes back to Achlioptas \cite{Ach03}; see also \cite[Lemma~24]{GHDPS26}. We include the short proof.

\begin{lemma}\label{lem:jl}
Let $F\in\R^{m\times N}$ be a random sign matrix, $x\in\R^N$ and $0<t<1$. Then
\[
 \Pr\bigl(\bigl|\|Fx\|^2-\|x\|^2\bigr|>t\|x\|^2\bigr)\le2e^{-mt^2/12}.
\]
\end{lemma}

\begin{proof}
We may assume $\|x\|=1$. Let $\epsilon_{jb}=\pm1$ be the signs of the entries of $F$. Then $m\|Fx\|^2=\sum_{j=1}^mZ_j^2$, where the $Z_j=\sum_b\epsilon_{jb}x_b$ are independent copies of a random variable $Z$ with $\E Z^2=1$ and $\E Z^4=3-2\sum_bx_b^4\le3$. For real $\theta$, $\E e^{\theta Z}=\prod_b\cosh(\theta x_b)\le e^{\theta^2/2}$. Let $\xi$ be a standard Gaussian variable independent of $Z$, and let $0\le\lambda<\frac12$. Since $e^{\lambda Z^2}=\E\bigl[e^{\sqrt{2\lambda}\,\xi Z}\bigm|Z\bigr]$,
\[
 \E e^{\lambda Z^2}=\E\,\E\bigl[e^{\sqrt{2\lambda}\,\xi Z}\bigm|\xi\bigr]\le\E e^{\lambda\xi^2}=(1-2\lambda)^{-1/2}.
\]
With $\lambda=t/(2+2t)$, Markov's inequality gives
\begin{align*}
 \Pr\Bigl(\sum_jZ_j^2>(1+t)m\Bigr)&\le e^{-\lambda(1+t)m}(1-2\lambda)^{-m/2}=e^{-m(t-\log(1+t))/2}\\
 &\le e^{-m(t^2/4-t^3/6)}\le e^{-mt^2/12},
\end{align*}
by $\log(1+t)\le t-t^2/2+t^3/3$ and $t<1$. For the lower tail, $e^{-u}\le1-u+u^2/2$ for $u\ge0$ gives $\E e^{-\lambda Z^2}\le1-\lambda+\frac32\lambda^2\le e^{-\lambda+3\lambda^2/2}$ for $\lambda>0$. With $\lambda=t/3$,
\[
 \Pr\Bigl(\sum_jZ_j^2<(1-t)m\Bigr)\le e^{\lambda(1-t)m}\bigl(\E e^{-\lambda Z^2}\bigr)^m\le e^{m(-\lambda t+3\lambda^2/2)}=e^{-mt^2/6}.
\]
The two bounds give the claim.
\end{proof}

\begin{proposition}\label{prop:baseline}
There are absolute constants $c_2>0$ and $d_1$ such that $C_d(\varepsilon)\ge c_2\,db_d$ for all $d\ge d_1$ and all $0<\varepsilon\le1$.
\end{proposition}

\begin{proof}
Let $m=d-1$ and $r=\lfloor(m/\log m)^{1/3}/256\rfloor$, and let $d$ be large enough that $r\ge8$. Place copies of $\mathcal R_r$ in $\lfloor m/(r-1)\rfloor$ mutually orthogonal $(r-1)$-dimensional subspaces of $\R^m$. This gives $N=r(r-1)\lfloor m/(r-1)\rfloor\ge r(m-r)$ distinct unit keys with $\sum_ik_i=0$, and $N\le rm\le m^2$. Put $\alpha=1-1/N$, so that $\frac12\le\alpha<1$.

\emph{Coefficient vectors.} Let $e_1,\dots,e_N$ be the standard basis of $\R^N$ and $\bar e=N^{-1}\sum_be_b$. For a binding $\pi$, a query $i$ and a label $b$ put
\[
 z=\sum_jG_{ij}e_{\pi(j)},\qquad x=\bar e+\alpha z-e_b .
\]
Then $\ip{\bar e}{z}=N^{-1}\sum_jG_{ij}=0$, $\|z\|^2=\sum_jG_{ij}^2=r$ and $z_b=G_{il}$ with $\pi(l)=b$, so
\[
 \|x\|^2=\alpha^2r+1-\frac1N-2\alpha z_b=\alpha^2r+\alpha-2\alpha z_b .
\]
For the target $b=\pi(i)$ we have $z_b=1$ and $\|x\|^2=\alpha^2r-\alpha$. For $b\ne\pi(i)$, $z_b$ is an off-diagonal Gram entry, so $z_b\le\frac12$ and $\|x\|^2\ge\alpha^2r$. The vector $x$ is determined by $i$, $b$ and the labels in the $4r-6$ slots $l$ with $G_{il}\ne0$, so at most $N^{4r-4}$ vectors $x$ arise.

\emph{One sign matrix for all bindings.} Let $F\in\R^{m\times N}$ be a random sign matrix and $t=1/(16r)$. By \cref{lem:jl} and a union bound, the probability that $|\|Fx\|^2-\|x\|^2|>t\|x\|^2$ for one of these vectors is at most
\[
 2N^{4r-4}\exp\Bigl(-\frac m{3072\,r^2}\Bigr)\le2\exp\Bigl(8r\log m-\frac m{3072\,r^2}\Bigr)<1,
\]
because $r^3\le m/(256^3\log m)$ gives $m/(3072\,r^2)\ge5461\,r\log m$. Fix $F$ outside this event and put $T=(1+t)(\alpha^2r-\alpha)$. Since $\frac12\le\alpha\le1$, $T\ge r/4-1\ge1$. For the target, $\|Fx\|^2\le T$. For $b\ne\pi(i)$,
\[
 \|Fx\|^2\ge(1-t)\alpha^2r=T+\alpha(1+t-2t\alpha r)\ge T+\tfrac78\alpha>T .
\]

\emph{The values and the lift.} Take the columns $w_b=Fe_b$ as values. They are unit vectors, and they are distinct: if $w_b=w_{b'}$ with $b\ne b'$, then on a read with target $b$ the vectors $x$ for the candidates $b$ and $b'$ differ by $e_{b'}-e_b$, so their images under $F$ coincide, against the strict separation above. The read is $y_i^\pi=\sum_jG_{ij}w_{\pi(j)}=Fz$, and $\bar w=N^{-1}\sum_bw_b=F\bar e$, so $Fx=\bar w+\alpha y_i^\pi-w_b$. Given $0<\varepsilon\le1$, apply \cref{lem:lift} with this $\alpha$, so that $S=N(1-\alpha)=1$, and with $c=\sqrt{1-\varepsilon^2/T}$, which lies in $[0,1)$ because $0<\varepsilon^2\le1\le T$. The squared distance from the lifted read to the lifted value $w_b'$ is $(1-c^2)\|Fx\|^2=\varepsilon^2\|Fx\|^2/T$. It is at most $\varepsilon^2$ for the target and larger than $\varepsilon^2$ for every other label. The lifted vectors lie in $\R^{m+1}=\R^d$, and $\varepsilon$ enters only through $c$. Finally, $r\ge(m/\log m)^{1/3}/512$ and $m-r\ge m/2$, so $N\ge m^{4/3}/(1024(\log m)^{1/3})\ge c_2\,db_d$ for large $d$, with $c_2=1/2048$.
\end{proof}

The second construction uses a large common key component and centred values. Let $q$ be a power of two. For a polynomial $\phi(t)=\lambda t^2+\beta t+\kappa$ over $\F_q$ define the \emph{centred quadratic word}
\[
 \nu_\phi(t,z)=\frac{\mathbf 1\{z=\phi(t)\}-1/q}{\sqrt{q-1}},\qquad(t,z)\in\F_q^2 .
\]
A direct computation gives $\|\nu_\phi\|=1$ and $\ip{\nu_\phi}{\nu_\chi}=(A-1)/(q-1)$, where $A$ is the number of $t$ with $\phi(t)=\chi(t)$. For distinct polynomials of degree at most two, $A\le2$, so $|\ip{\nu_\phi}{\nu_\chi}|\le1/(q-1)$. For fixed $(\lambda,\beta)$ the $q$ words with $\kappa\in\F_q$ sum to zero.

\begin{proposition}\label{prop:nearone}
Let $q\ge64$ be the largest power of two with $q^2\le d-1$.
\begin{enumerate}
\item If $\varepsilon\le1$ and $\Delta\le3/128$, let $r-1$ be the largest power of two with $r-1\le\min\{q/32,3/(64\Delta)\}$ (where $3/0=\infty$). Then $C_d(\varepsilon)\ge q^2r$.
\item If $\varepsilon>1$ is fixed, let $r-1$ be the largest power of two with $r-1\le q/32$. Then $C_d(\varepsilon)\ge q^2r$ for all large $d$.
\end{enumerate}
\end{proposition}

\begin{proof}
In both cases $2\le r-1\le q/32$. The keys are $q^2/(r-1)$ orthogonal copies of $\mathcal R_r$ in $\R^{q^2}$, so $N=q^2r$ and $\sum_ik_i=0$. Each row of $G$ has squared norm $r$ and absolute sum $Z=2r-2\le q/16$. For the values choose $qr$ distinct pairs $(\lambda,\beta)\in\F_q^2$ and take all $q$ centred quadratic words of each pair; they sum to zero and have coherence at most $\nu=1/(q-1)$. Let $y=y_i^\pi$, $a=\pi(i)$, $b\ne a$, and $z_c=\ip{y}{v_c}$. Since $z_a=1+\sum_{j\ne i}G_{ij}H_{\pi(j)a}$, and $z_b$ contains one Gram entry at most $\frac12$ plus terms bounded by $\nu|G_{ij}|$,
\begin{equation}\label{eq:rootcontrol}
 z_a\ge1-\nu(Z-1)\ge\frac{15}{16},\qquad z_b\le\frac12+\nu Z\le\frac58,\qquad\|y\|^2\le r+\nu(Z^2-r)\le2r .
\end{equation}
Here $\nu(Z-1)=(2r-3)/(q-1)\le1/16$ and $\nu Z\le1/8$, and the norm bound separates the diagonal terms $\sum_jG_{ij}^2=r$ from the others.

Let $\alpha=1/(16r)$, so $\alpha^2\|y\|^2\le\alpha/8$. By \eqref{eq:rootcontrol},
\[
 \|\alpha y-v_a\|^2\le1-\tfrac74\alpha<T:=1-\tfrac32\alpha<1-\tfrac54\alpha\le\|\alpha y-v_b\|^2 .
\]
In case (1), $r\le2(r-1)\le3/(32\Delta)$, so $\Delta\le3\alpha/2$ and $T\le\varepsilon^2$. In case (2), $T<1<\varepsilon^2$. Put
\[
 c^2=\frac{\varepsilon^2-T}{(S-1)^2-T}\in[0,1),
\]
which is possible since $S=N(1-\alpha)$ is large. By \cref{lem:lift} the squared distances of the lifted configuration are the image of the old ones under the increasing affine map $x\mapsto c^2(S-1)^2+(1-c^2)x$, which sends $T$ to $\varepsilon^2$. So the correct distances are at most $\varepsilon$ and the others exceed it. The lifted vectors lie in $\R^{q^2+1}\subseteq\R^d$.
\end{proof}

Since $q>\sqrt{d-1}/2$, part (1) of \cref{prop:nearone} gives, when $\Delta\le3/128$,
\[
 C_d(\varepsilon)\ge\frac{d-1}4\min\Bigl\{\frac q{64},\frac3{128\Delta}\Bigr\}\ge c\,d\min\{\sqrt d,\Delta^{-1}\}.
\] When $\Delta>3/128$ we have $\min\{\sqrt d,\Delta^{-1}\}<43\le43\,b_d$, and \cref{prop:baseline} suffices. This proves the lower bound in \cref{thm:E} for $\varepsilon\le1$, and \cref{prop:nearone}(2) proves it for fixed $\varepsilon>1$.

\subsection{Signed sums in a redundant family}\label{sec:cut}

The upper bound needs a lower bound on correlations between two disjoint, jointly chosen, small subfamilies of a large family of unit vectors.

\begin{lemma}[Signed cuts]\label{lem:cut}
Let $d\ge4096$, $M\ge d^{5/4}$, and let $u_1,\dots,u_M\in\R^d$ be unit vectors, repetitions allowed, with $\Psi_{pq}=\ip{u_p}{u_q}$. For $16\le m\le M$ let
\[
 D_m=\max\Bigl|\sum_{p\in I,\,q\in J}\xi_p\eta_q\Psi_{pq}\Bigr| ,
\]
the maximum over disjoint $I,J\subseteq[M]$ with $|I|+|J|\le m$ and over signs $\xi_p,\eta_q\in\{-1,1\}$. Then
\begin{enumerate}
\item $D_m\ge c_1m^{3/2}/\sqrt d$ with $c_1=1/(8448\sqrt3)$;
\item if $m\le\sqrt d$ and $k$ is an integer with $1\le k\le\min\{m/16,(\log d)/96\}$, then $D_m\ge m^{3/2}\sqrt k/(128\sqrt d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\sigma=\sqrt{m/d}$ and $m_0=\lfloor m/4\rfloor$, so $m/8\le m_0\le m/4$. Fix $k$, with $k=1$ for part (1).

\emph{Large entries.} Call $p\ne q$ adjacent if $|\Psi_{pq}|\ge\sqrt k\,\sigma$. Suppose there is a matching of $m_0$ edges $(p_t,q_t)$. Take independent uniform signs $\xi_{p_t}$ and put $\eta_{q_t}=\xi_{p_t}\operatorname{sgn}\Psi_{p_tq_t}$. The expected signed sum over $I=\{p_t\}$ and $J=\{q_t\}$ is $\sum_t|\Psi_{p_tq_t}|\ge m_0\sqrt k\,\sigma\ge m^{3/2}\sqrt k/(8\sqrt d)$, which proves both parts. Otherwise delete the endpoints of a maximal matching, fewer than $m/2$ indices. The remaining set $R$ has $n\ge M/2$ elements, and $|\Psi_{pq}|<\sqrt k\,\sigma$ for distinct $p,q\in R$.

\emph{Good rows.} Call $p\in R$ good if $\sum_{q\in R\setminus\{p\}}\Psi_{pq}^2\ge n/(4d)$. More than $n/2$ rows are good. Otherwise take a set $\mathcal B$ of $l\ge n/2$ rows that are not good. The Gram matrix of $\mathcal B$ has trace $l$ and rank at most $d$, so its off-diagonal squared sum is at least $l^2/d-l$, while it is less than $ln/(4d)$. This forces $l<d+n/4$, but $n\ge d^{5/4}/2\ge4d$ gives $l\ge n/2\ge d+n/4$.

\emph{Part (1).} Let $J$ be a uniform $m_0$-subset of $R$. For a good row $p$, conditional on $p\notin J$, the sum $T_p=\sum_{q\in J}\Psi_{pq}^2$ has mean at least $m_0/(4d)\ge\sigma^2/32$. The inclusion indicators are negatively correlated and each $\Psi_{pq}^2<\sigma^2$, so $\operatorname{Var}T_p\le\sigma^2\E T_p$ and $\E T_p^2\le33(\E T_p)^2$. By the Paley--Zygmund inequality \cite{PZ32} $T_p\ge\E T_p/2\ge\sigma^2/64$ with conditional probability at least $1/132$. As $\Pr(p\notin J)\ge1-m_0/n\ge\frac12$, the expected number of good $p\notin J$ with $T_p\ge\sigma^2/64$ is at least $n/528$. Fix such a $J$ and let $I$ consist of $\min\{m_0,\lceil n/528\rceil\}\ge m/1056$ of these rows. With independent uniform signs $\eta_q$ on $J$, the sum $Z_p=\sum_{q\in J}\eta_q\Psi_{pq}$ has $\E Z_p^2=T_p$ and $\E Z_p^4\le3T_p^2$, so $\E|Z_p|\ge\sqrt{T_p/3}\ge\sigma/(8\sqrt3)$ by H\"older's inequality. Fix signs with $\sum_{p\in I}|Z_p|\ge|I|\sigma/(8\sqrt3)$ and let $\xi_p=\operatorname{sgn}Z_p$. Then $D_m\ge(m/1056)\sigma/(8\sqrt3)=c_1m^{3/2}/\sqrt d$.

\emph{Part (2): one row.} Draw $Q_1,\dots,Q_{m_0}$ independently and uniformly from $R$, with independent uniform signs $\eta_1,\dots,\eta_{m_0}$. Fix a good row $p$, put $a_q=\Psi_{pq}$ for $q\ne p$ and $a_p=0$. Then $\E a_{Q}^2\ge1/(4d)$ and $|a_Q|<\sqrt k\,\sigma$ for a uniform $Q\in R$. We claim
\begin{equation}\label{eq:batch}
 \Pr\Bigl(\sum_j\eta_ja_{Q_j}\ge\sqrt k\,\sigma/16\Bigr)\ge e^{-12k}.
\end{equation}
Split the draws into $k$ batches of nearly equal size; since $m_0\ge m/8\ge2k$, each has at least $m_0/(2k)\ge m/(16k)$ draws.

Suppose first that the entries with $|a_q|\le\sigma/\sqrt k$ supply at least $1/(8d)$ of $\E a_Q^2$. Replace the other entries by zero. A batch sum $X$ then has variance $V\ge\frac m{16k}\cdot\frac1{8d}=\frac{\sigma^2}{128k}$ and $\E X^4\le3V^2+(\sigma^2/k)V\le131V^2$. The Paley--Zygmund inequality for $X^2$ and the symmetry of $X$ give $\Pr(X\ge\sqrt{V/2})\ge1/1048$. With probability at least $1048^{-k}$ this holds in every batch, and then the truncated sum is at least $k\sqrt{\sigma^2/(256k)}=\sqrt k\,\sigma/16$. Conditional on all indices and on the signs of the retained terms, the sum of the removed terms is symmetric, so it is nonnegative with probability at least $\frac12$. This gives probability at least $\frac12\,1048^{-k}\ge e^{-8k}$.

Otherwise the entries with $\sigma/\sqrt k<|a_q|<\sqrt k\,\sigma$ supply at least $1/(8d)$ of the second moment, and $k\ge2$. Group them in classes $2^t\sigma/\sqrt k<|a_q|\le2^{t+1}\sigma/\sqrt k$ with $t\ge0$ and $2^t<k$. Since $\sum_{t\ge0}(t+1)^{-2}<2$, some class supplies at least $1/(16d(t+1)^2)$, and a uniform draw hits it with probability $p_t\ge k/(64m\,4^t(t+1)^2)$. Regroup the draws into $\ell=\lceil k/2^t\rceil\le2k/2^t$ batches of nearly equal size; each has at least $m_0/(2\ell)\ge m/(16\ell)$ draws, and is hit with probability at least
\[
 (1-e^{-1})\min\Bigl\{1,\frac{mp_t}{16\ell}\Bigr\}\ge\frac{1-e^{-1}}{2048\cdot2^t(t+1)^2}.
\]
In each batch take the first hit. Require all batches to be hit and each chosen term to be positive. Then the chosen terms sum to at least $\ell2^t\sigma/\sqrt k\ge\sqrt k\,\sigma$. Given the indices and the chosen signs, the remaining sum is symmetric and is nonnegative with probability at least $\frac12$. The total probability is at least $\frac12\bigl[(1-e^{-1})/(4096\cdot2^t(t+1)^2)\bigr]^{\ell}$. Its negative logarithm is at most $\log2+\ell\,(8.78+t\log2+2\log(t+1))$, which is at most $11.6k$ for $t=1$ and smaller for all other $t$, since $\ell=k$ for $t=0$ and $\ell\le2k/2^t$ for $t\ge1$. This proves \eqref{eq:batch}.

\emph{Part (2): many rows.} Since $k\le(\log d)/96$, $e^{-12k}\ge d^{-1/8}$. For a fixed row $p$, the probability that two draws coincide or that some $Q_j=p$ is at most $m_0^2/n\le(d/16)/(d^{5/4}/2)=d^{-1/4}/8\le d^{-1/8}/2$. So with probability at least $d^{-1/8}/2$ the event in \eqref{eq:batch} holds, the $Q_j$ are distinct and none equals $p$. The expected number of good rows with this property is at least $nd^{-1/8}/4\ge d^{9/8}/8>m_0$. Fix such a draw, let $J=\{Q_j\}$ with signs $\eta_j$, let $I$ be $m_0$ of these rows and $\xi_p=1$. Then $D_m\ge m_0\sqrt k\,\sigma/16\ge m^{3/2}\sqrt k/(128\sqrt d)$.
\end{proof}

\subsection{The upper bound}\label{sec:radiusupper}

\begin{proposition}\label{prop:radiusupper}
There are $C_3$ and $d_2$ such that, for $d\ge d_2$ and $0<\varepsilon\le1$, every configuration in $\R^d\times\R^d$ with the common radius $\varepsilon$ and $N>3d^{5/4}$ satisfies $N\Delta\le d+1$ or $N\le C_3\,db_d$.
\end{proposition}

\begin{proof}
We take $d_2\ge2^{20}$, so that $N>3d^{5/4}\ge96d$. Let $\omega_i=\sum_jG_{ij}$ and $\vartheta=\tr(PGP)=N-\frac1N\sum_i\omega_i$. Since $PGP$ has rank at most $d$, $\|GP\|_F^2\ge\|PGP\|_F^2\ge\vartheta^2/d$.

\emph{Case $\vartheta<N/2$.} Then some $\omega_i>N/2$. The correct error at $i$ is $y_i^\pi-v_{\pi(i)}=\sum_j(G-I)_{ij}v_{\pi(j)}$. Averaging its squared norm over $\pi$ with \cref{lem:moments},
\[
 \varepsilon^2\ge(1-\tau)(\omega_i-1)^2+\frac{N\tau}{N-1}\bigl\|P(G-I)_{i,:}^{\top}\bigr\|^2 .
\]
Since $\varepsilon\le1$ and $\omega_i-1>(N-2)/2$, we get $1-\tau\le4/(N-2)^2\le1/N$ for $N\ge8$, so $N\tau/(N-1)\ge1$. Applying the same average to every row and summing,
\[
 N\varepsilon^2\ge\|(G-I)P\|_F^2=\|GP\|_F^2-2\vartheta+N-1\ge N-1-d+\frac{(\vartheta-d)^2}d ,
\]
so $N\Delta\le d+1$.

\emph{Case $\vartheta\ge N/2$.} Then $\|GP\|_F^2\ge N^2/(4d)$, so some row $i$ has $\sum_j(G_{ij}-\bar g_i)^2\ge N/(4d)$, where $\bar g_i$ is the row mean. Fix any $j\ne i$. Remove the positions $i$, $j$ and, if $N$ is odd, one more position, leaving $2M$ positions with $M=\lfloor(N-2)/2\rfloor$. Removing an entry $x_0\in[-1,1]$ from a list decreases its centred sum of squares by at most $4$, since the old sum is at most the sum of squared deviations from the new mean. So the remaining entries $x_l=G_{il}$ have centred sum of squares at least $N/(4d)-12\ge N/(8d)$, since $N\ge96d$. In a uniform perfect matching of the $2M$ positions each pair occurs with probability $1/(2M-1)$, and $\sum_{l<h}(x_l-x_h)^2=2M\sum_l(x_l-\bar x)^2$. So some matching $\{(l_p,h_p)\}_{p\le M}$ satisfies
\begin{equation}\label{eq:keyener}
 \sum_{p=1}^Mw_p^2\ge\frac N{8d},\qquad w_p=G_{il_p}-G_{ih_p}.
\end{equation}

\emph{A closest pair.} Let $v_a,v_b$ be a closest pair of values, $\delta_0=\|v_a-v_b\|>0$, $\Theta=v_a-v_b$ and $v_*=(v_a+v_b)/2$. Consider bindings with $\{\pi(i),\pi(j)\}=\{a,b\}$ and put $X=\sum_{l\ne i,j}G_{il}v_{\pi(l)}+G_{ij}v_*$. If $\pi(i)=a$, the correct error at $i$ is $X-G_{ij}\Theta/2$ and the error against $b$ is $X+(1-G_{ij}/2)\Theta$. If $\pi(i)=b$, they are $X+G_{ij}\Theta/2$ and $X-(1-G_{ij}/2)\Theta$. Averaging the two radius conditions of each kind,
\begin{equation}\label{eq:window}
 \varepsilon^2-\bigl(1-\tfrac12G_{ij}\bigr)^2\delta_0^2<\|X\|^2\le\varepsilon^2-\tfrac14G_{ij}^2\delta_0^2 .
\end{equation}
This window has width $(1-G_{ij})\delta_0^2\le2\delta_0^2$ and does not depend on the other labels.

Pair the remaining labels into $M$ pairs, fixing one leftover label in the leftover position if $N$ is odd, and let $V_1,\dots,V_M$ be their differences; each has length at least $\delta_0$. For a bijection $\varrho$ from position pairs to label pairs and orientations $\sigma_p\in\{-1,1\}$,
\[
 X=X_0+\frac12\sum_p\sigma_pw_pV_{\varrho(p)},
\]
with $X_0$ independent of the orientations. Let $I,J$ be disjoint sets of position pairs, fix all orientations, and multiply those in $I$ by $\varsigma\in\{\pm1\}$ and those in $J$ by $\varsigma'\in\{\pm1\}$. Then $X=X_1+\varsigma\alpha+\varsigma'\beta$, and $\sum_{\varsigma,\varsigma'}\varsigma\varsigma'\|X\|^2=8\ip\alpha\beta$. By \eqref{eq:window} the left side has absolute value at most $4\delta_0^2$, so
\begin{equation}\label{eq:cross}
 \Bigl|\sum_{p\in I,\,p'\in J}\sigma_p\sigma_{p'}w_pw_{p'}\ip{V_{\varrho(p)}}{V_{\varrho(p')}}\Bigr|\le2\delta_0^2 .
\end{equation}

\emph{Attenuation.} Order $|w_p|$ as $\lambda_1\ge\dots\ge\lambda_M$, and apply \cref{lem:cut} to the unit vectors $V_q/\|V_q\|$; note $M\ge(N-3)/2\ge d^{5/4}$. Given $m$, let $I',J'$ and signs $\xi,\eta$ attain $D_m$. Choose $\varrho$ so that the label pairs in $I'\cup J'$ go to position pairs among the $m$ with the largest $|w_p|$, and let $I,J$ be their preimages. If $\lambda_m>0$, choose independent orientations with
\[
 \E\sigma_p=\xi_{\varrho(p)}\frac{\lambda_m\delta_0}{w_p\|V_{\varrho(p)}\|}\ (p\in I),\qquad \E\sigma_{p'}=\eta_{\varrho(p')}\frac{\lambda_m\delta_0}{w_{p'}\|V_{\varrho(p')}\|}\ (p'\in J);
\]
these means lie in $[-1,1]$. Taking expectations in \eqref{eq:cross} gives $\lambda_m^2\delta_0^2D_m\le2\delta_0^2$, so
\begin{equation}\label{eq:attenuate}
 \lambda_m^2D_m\le2 ,
\end{equation}
which also holds if $\lambda_m=0$.

\emph{Summation.} Let $k_0=\lfloor(\log d)/96\rfloor$ and $m_1=\lceil(d/k_0)^{1/3}\rceil$; for large $d$ we have $k_0\ge1$ and $16k_0\le m_1\le\sqrt d$. Use $\lambda_m^2\le4$ for $m<m_1$, \cref{lem:cut}(2) with $k=k_0$ for $m_1\le m\le\sqrt d$, and \cref{lem:cut}(1) for $m>\sqrt d$. With $\sum_{m\ge x}m^{-3/2}\le3x^{-1/2}$ for $x\ge1$,
\[
 \sum_{p=1}^Mw_p^2=\sum_{m=1}^M\lambda_m^2\le4m_1+256\sqrt{\frac d{k_0}}\cdot\frac3{\sqrt{m_1}}+\frac{2\sqrt d}{c_1}\cdot\frac{3}{\sqrt{\lfloor\sqrt d\rfloor}}\le C_4\,b_d ,
\]
because $(d/k_0)^{1/3}=O(b_d)$ and $d^{1/4}=o(b_d)$. With \eqref{eq:keyener}, $N\le8C_4\,db_d$.
\end{proof}

Combining \cref{prop:radiusupper} with $N<32d^{3/2}+1$ from \cref{thm:A}, for $d\ge d_2$ and $0<\varepsilon\le1$,
\begin{align*}
 C_d(\varepsilon)&\le\max\Bigl\{3d^{5/4},\ \min\Bigl\{\frac{d+1}\Delta,\,32d^{3/2}+1\Bigr\},\ C_3\,db_d\Bigr\}\\
 &\le C\,d\max\{b_d,\min(\sqrt d,\Delta^{-1})\}.
\end{align*}
For $\varepsilon>1$ the upper bound $32d^{3/2}+1$ is \cref{thm:A}. This completes the raw part of \cref{thm:E}.

\begin{remark}[Size of the constants]\label{rem:constants}
The constants in \cref{prop:radiusupper} are large. The proof uses $d\ge2^{20}$, and $k_0\ge1$ requires $d\ge e^{96}>4\cdot10^{41}$. The constant $8C_4$ that the summation gives is at least $2.8\cdot10^4$. So the factor $(\log d)^{-1/3}$ supplied by \cref{lem:cut}(2) is purely asymptotic. \Cref{lem:cut}(1) alone separates the exponents, with explicit constants. Let $d\ge2^{20}$, put $m_*=(3\sqrt d/(4c_1))^{2/3}$, and run the summation with $\lambda_m^2\le4$ for $m<\lceil m_*\rceil$ and \cref{lem:cut}(1) for $m\ge\lceil m_*\rceil$. This gives $\sum_pw_p^2<4m_*+6\sqrt d/(c_1\sqrt{m_*})=12m_*$. Hence every configuration with the common radius $\varepsilon\le1$ and $N>3d^{5/4}$ satisfies $N\Delta\le d+1$ or $N\le96\,m_*d<4.8\cdot10^4\,d^{4/3}$. The bound $96\,m_*d$ is below $d^{3/2}/8$ only for $d>2.9\cdot10^{33}$. \Cref{thm:E} is a statement about rates of growth. It does not describe the widths used in practice.
\end{remark}

\begin{remark}\label{rem:window}
The proof uses the strict lower end of the window \eqref{eq:window}, which comes from a single radius serving the target on one read and the competitor on another. If only the correct distance is bounded, or if the radius may depend on the binding, the four values of $\|X\|^2$ need not lie in a common window, and \eqref{eq:cross} fails. In the first case the capacity is unbounded for $d_k\ge3$ and $d_v\ge2$ \cite[Example~4]{GHDPS26}. A closest pair of values does not by itself bound the identification capacity, as explained in \cite[App.~G.3]{GHDPS26}. Here the closest pair is useful because the window \eqref{eq:window} confines $\|X\|^2$ to an interval of width at most $2\delta_0^2$ that does not depend on the other labels. A configuration with $\tr(PGP)\ge N/2$, for instance any key set with $\sum_ik_i=0$, is limited to order $db_d$ for every $\varepsilon\le1$. The constructions of \cref{prop:nearone} reach larger sizes through a large common key component and centred values.
\end{remark}

\subsection{Normalized reads}

\begin{proposition}\label{prop:normalizedradius}
Let $C^\circ(\varepsilon)$ denote the capacity for the normalized common radius.
\begin{enumerate}
\item For fixed $0<\varepsilon<\sqrt2$ and equal widths $d$, $C^\circ(\varepsilon)$ has order $d^{3/2}$.
\item For any widths, $C^\circ(\sqrt2)=\min(d_k,d_v)+1$, and for $\varepsilon>\sqrt2$,
\[
 C^\circ(\varepsilon)=\min\Bigl\{\min(d_k,d_v)+1,\ \Bigl\lceil\frac2{\varepsilon^2-2}\Bigr\rceil\Bigr\}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Put $h=1-\varepsilon^2/2$. For a unit value $v$ and a read $y\ne0$, $\|\hat y-v\|\le\varepsilon$ if and only if $\ip{\hat y}v\ge h$.

(1) The upper bound is \cref{thm:A}. For the lower bound use the keys and values of the proof of \cref{prop:nearone} with $r-1$ the largest power of two at most $q/32$, and lift them by \cref{lem:lift} with $\alpha=\frac12$, $S=N/2$ and
\[
 c=h-\frac{3\alpha(1-h^2)}{4hS}\in(0,1)
\]
for large $d$. By \cref{lem:lift}, with $z_b=\ip{y}{v_b}$ and $\varrho=\alpha^2(1-c^2)\|y\|^2/(c^2S^2)$,
\[
 \ip{\hat y'}{v_b'}=\frac{c+\alpha(1-c^2)z_b/(cS)}{\sqrt{1+\varrho}} .
\]
So $\ip{\hat y'}{v'_b}\ge h$ if and only if $z_b\ge\theta$, where
\[
 \theta=\frac{cS}{\alpha(1-c^2)}\bigl(h\sqrt{1+\varrho}-c\bigr)=\frac{3c(1-h^2)}{4h(1-c^2)}+\frac{cSh}{\alpha(1-c^2)}\bigl(\sqrt{1+\varrho}-1\bigr).
\]
The first term tends to $\frac34$ because $c\to h$. The second is between $0$ and $h\alpha\|y\|^2/(2cS)\le h\alpha r/(cS)=O(1/q^2)$ by \eqref{eq:rootcontrol}. Hence $\theta\to\frac34$ uniformly over all reads, and \eqref{eq:rootcontrol} places every correct score $z_a\ge\frac{15}{16}$ above $\theta$ and every incorrect score $z_b\le\frac58$ below it, for large $d$. This gives $N=q^2r\ge c\,d^{3/2}$.

(2) Let $\varepsilon\ge\sqrt2$, so $h\le0$, and let $N\ge2$. Every incorrect score satisfies $\ip{y_i^\pi}{v_b}<h\|y_i^\pi\|\le0$. Fix $\pi$ and let $H_\pi$ be the value Gram matrix in slot order, $(H_\pi)_{jl}=H_{\pi(j)\pi(l)}$. The matrix $GH_\pi$ has entries $\ip{y_i^\pi}{v_{\pi(l)}}$, so its off-diagonal entries are negative. Its eigenvalues are real and nonnegative, since $GH_\pi$ has the same characteristic polynomial as $G^{1/2}H_\pi G^{1/2}$. Take $\beta$ larger than all eigenvalues and diagonal entries of $GH_\pi$. Then $\beta I-GH_\pi$ is entrywise positive, and if $GH_\pi$ is singular its spectral radius is $\beta$. By Perron's theorem \cite[Ch.~8]{HJ85} this eigenvalue is algebraically simple, so $0$ is a simple eigenvalue of $GH_\pi$. In all cases $N-1\le\rank(GH_\pi)\le\min(d_k,d_v)$.

If $h<0$, then the sum of the scores at one query is less than $(1+(N-1)h)\|y_i^\pi\|$, since the correct score is at most $\|y_i^\pi\|$. On the other hand, since $\E v_{\pi(j)}=\mu$ for every $j$,
\[
 \E_\pi\sum_{i,l}\ip{y_i^\pi}{v_{\pi(l)}}=\sum_{i,j}G_{ij}\,\E\Bigl\langle v_{\pi(j)},\sum_bv_b\Bigr\rangle=\frac1N\Bigl\|\sum_ik_i\Bigr\|^2\Bigl\|\sum_bv_b\Bigr\|^2\ge0 .
\]
Hence $1+(N-1)h>0$, that is, $N<1+2/(\varepsilon^2-2)$, or $N\le\lceil2/(\varepsilon^2-2)\rceil$.

Conversely, for $N\le\min(d_k,d_v)+1$ take regular simplices of $N$ points as keys and as values. By \cref{lem:simplex} the normalized read is $v_{\pi(i)}$, so the correct score is $1$ and every incorrect score is $-1/(N-1)$. The criterion holds when $-1/(N-1)<h$, which is automatic at $\varepsilon=\sqrt2$ and equivalent to $N<1+2/(\varepsilon^2-2)$ for $\varepsilon>\sqrt2$.
\end{proof}

\section{Exact recall}\label{sec:exact}

The raw read reconstructs exactly at most $d_k$ associations \cite[Thm.~25]{GHDPS26}. After normalization one more is possible \cite[Example~30]{GHDPS26}, and no more. The upper bound rests on the following extension of the coefficient rigidity of \cite[Lemma~9]{GHDPS26} from exact equality to positive multiples. Its first step is their exchange argument.

\begin{theorem}\label{thm:rigid}
Let $N\ge3$ and $C\in\R^{N\times N}$. The reads $y_i^\pi=\sum_jC_{ij}v_{\pi(j)}$ are positive multiples of $v_{\pi(i)}$ for all $\pi$ and $i$ if and only if there are numbers $\sigma_i>0$ and $t_i$ with $C_{ij}=t_i$ for $j\ne i$, $C_{ii}=\sigma_i+t_i$, and $t_i\sum_bv_b=0$ for every $i$.
\end{theorem}

\begin{proof}
Sufficiency is clear, since then $y_i^\pi=\sigma_iv_{\pi(i)}+t_i\sum_bv_b$. For necessity fix $i$ and distinct $j,l\ne i$, and let $u,v,w$ be the values placed in the slots $i,j,l$. Exchanging $v$ and $w$ changes the read at $i$ by $(C_{ij}-C_{il})(v-w)$, and both reads are multiples of $u$. Suppose $C_{ij}\ne C_{il}$. Since any three distinct labels can be placed in the slots $i,j,l$, the difference $v_b-v_c$ is a nonzero multiple of $v_a$ for all distinct $a,b,c$. As $\ip{v_b-v_c}{v_b+v_c}=0$, this gives $\ip{v_a}{v_b}+\ip{v_a}{v_c}=0$. Cycling $a,b,c$ shows that the three inner products vanish. But then $v_b-v_c$ is orthogonal to $v_a$ and a nonzero multiple of it, which is impossible. So each row of $C$ is constant off the diagonal, $C_{ij}=t_i$ for $j\ne i$, and $y_i^\pi=\sigma_iv_a+t_i\sum_bv_b$ with $\sigma_i=C_{ii}-t_i$ and $a=\pi(i)$. Every label occurs as $a$. If $t_i\sum_bv_b\ne0$, it would be parallel to every $v_a$, which is impossible for three distinct unit vectors. So $t_i\sum_bv_b=0$ and $\sigma_i>0$.
\end{proof}

\begin{corollary}\label{cor:exactnorm}
For $d_k\ge1$ and $d_v\ge2$, the capacity for exact recall after normalization is $d_k+1$.
\end{corollary}

\begin{proof}
If all reads are the same positive multiple of their targets, the upper bound is \cite[Remark~37]{GHDPS26}; the point here is that the multiple may depend on the read. Let $N\ge3$ and apply \cref{thm:rigid} with $C=G$. By symmetry $t_i=G_{ij}=G_{ji}=t_j$ for all $i\ne j$, so $G=(1-t_0)I+t_0\one\one^{\top}$. Distinct unit keys give $t_0<1$, so $G$ has the eigenvalue $1-t_0>0$ with multiplicity $N-1$, and $N-1\le\rank G\le d_k$. If $N\le2$ then $N\le d_k+1$ trivially. Conversely, take $n=d_k+1$ regular simplex keys in $\R^{d_k}$ and as values the vertices of a regular $n$-gon in a plane, centred at the origin (for $n=2$, two antipodal vectors). By \cref{lem:simplex} every read is $\frac n{n-1}v_{\pi(i)}$. This lower bound is \cite[Example~30]{GHDPS26}.
\end{proof}

Next consider $H$ heads; in the rest of this section $H$ denotes the number of heads. Each key $k_i\in\R^{Hd_k}$ and each stored encoding $u_x\in\R^{Hd_v}$ is a unit vector, split into blocks $k_i^{(g)}\in\R^{d_k}$ and $u_x^{(g)}\in\R^{d_v}$. Head $g$ stores $S^{(g)}_\pi=\sum_ju^{(g)}_{\pi(j)}k_j^{(g)\top}$. A matrix $W_O$ maps the concatenated head reads to the output, and exact reconstruction asks that
\[
 W_O\bigl(S^{(1)}_\pi k_i^{(1)},\dots,S^{(H)}_\pi k_i^{(H)}\bigr)=v_{\pi(i)}
\]
for distinct unit targets $v_x\in\R^{d_v}$, all $\pi$ and all $i$. This is the setting of \cite[App.~I]{GHDPS26}, who proved $Hd_k\le N\le Hd_k+1$ for the capacity \cite[Cor.~61]{GHDPS26}.

\begin{theorem}\label{thm:heads}
For $H\ge1$, $d_k\ge1$ and $d_v\ge2$, exact reconstruction with $H$ heads and a freely chosen output projection has capacity $Hd_k+1$.
\end{theorem}

\begin{proof}
The upper bound is \cite[Thm.~59]{GHDPS26} with key dimension $Hd_k$. For the lower bound let $D=Hd_k$ and $N=D+1$. Take a regular simplex of $N$ unit keys in $\R^D$, the vertices $v_x$ of a regular $N$-gon centred at the origin in a plane of $\R^{d_v}$ as targets, $u_x^{(g)}=v_x/\sqrt H$ in every head, and
\[
 W_O=\sqrt H\,\frac D{D+1}\,[\,I\ \cdots\ I\,].
\]
Then $u_x$ is a unit vector, and the output is
\[
 \frac D{D+1}\sum_j\Bigl(\sum_g\ip{k_i^{(g)}}{k_j^{(g)}}\Bigr)v_{\pi(j)}=\frac D{D+1}\Bigl(v_{\pi(i)}-\frac1D\sum_{j\ne i}v_{\pi(j)}\Bigr)=v_{\pi(i)},
\]
because $\sum_{j\ne i}v_{\pi(j)}=-v_{\pi(i)}$.
\end{proof}

\Cref{cor:exactnorm,thm:heads} together prove \cref{thm:F}. In both, the extra association comes from the zero eigenvalue of the simplex Gram matrix on the constant vector, which the values do not see because they sum to zero.

\section{Computer checks}\label{sec:computer}

All proofs above are complete without computation. The supplement contains Python scripts that check the identities, the constructions and \cref{ex:1437}. They use NumPy, SciPy and SymPy, and exact rational arithmetic from the standard library where stated. Each script prints a short report and stops with an error if a check fails.

\begin{enumerate}
\item \texttt{check\_code\_1437.py} verifies \cref{ex:1437}. It builds the two Gram matrices of order $1437$ as integer overlap counts: affine lines over $\F_{479}$ evaluated at $t=0,1$ with slopes $0,1,2$, and the first $1437$ polynomials of degree at most two over $\F_{31}$. It confirms the entry sets and row sums used in \cref{thm:codes}. For each query $i$, competitor slot $j$, target $a$ and competitor $b$, the worst placement of the other labels is found by the rearrangement oracle of \cite[Thm.~39]{GHDPS26}, in the form stated after \cref{ex:1437}. The number of slots $l$ with a given weight $G_{il}$ and of labels with a given difference $H_{ca}-H_{cb}$ are integers, so the minimum is computed exactly in multiples of $1/62$. The script reports the worst score differences $23/62$ and $25/62$, and confirms one minimizer by an explicit sort.
\item \texttt{check\_identification.py} checks \cref{lem:four,lem:flips} in exact rational arithmetic on random rational unit vectors, \cref{lem:lists} on random sorted lists, and, by enumeration of all bindings for $N=4,5$, the inequality of \cref{lem:flips} on configurations that identify every binding.
\item \texttt{check\_planar.py} illustrates \cref{prop:planarkeys,prop:planarvalues}. For random configurations with $N=\max(d_k,d_v)+2$ it builds the binding of the proofs and confirms with a linear program that no matrix $A$ identifies it, while random bindings are usually identifiable. This is a floating-point illustration, not part of a proof.
\item \texttt{check\_moments.py} verifies in exact arithmetic, by enumeration of $S_N$ for $N\le6$, \cref{lem:moments}, the identities in the proof of \cref{thm:rankgap} (the row identities, the uniformity of the coupled bindings, \eqref{eq:err} and the weighted comparison), and the error vectors and the four-sign identity in the proof of \cref{prop:radiusupper}.
\item \texttt{check\_codes.py} verifies in exact arithmetic the properties of root blocks and of centred quadratic words over $\F_4$, $\F_8$ and $\F_{16}$, and the estimates \eqref{eq:rootcontrol} and the thresholds of \cref{prop:nearone} on random reads at $q=64$, $r=3$, $N=12288$. It also evaluates the threshold $\theta$ of \cref{prop:normalizedradius} at $q=64$.
\item \texttt{check\_endpoints.py} checks the multi-head construction of \cref{thm:heads} for $(H,d_k)=(2,2),(2,3),(3,2)$ over all bindings, and the simplex reads of \cref{lem:simplex} in exact arithmetic for $N\le7$.
\item \texttt{check\_constants.py} evaluates the numerical constants in the proofs of \cref{thm:A,lem:cut,prop:radiusupper,prop:baseline} and in \cref{rem:constants}, verifies with SymPy the identity used in the proof of \cref{cor:nm} and the elementary inequalities in the proof of \cref{lem:jl}, and evaluates the ratios in \cref{rem:nmsharp}.
\end{enumerate}

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item \emph{Per-binding linear reads in higher dimensions.} For $\min(d_k,d_v)\ge3$ the best upper bound for $\Nlin$ is $\max\{83,3d_kd_v\}$ \cite[Thm.~14]{GHDPS26}, while the best lower bound is the Hebbian one, of order $B\sqrt s$ when $B$ is at most a fixed power of $s$. \Cref{thm:C} shows that the two classes agree in the plane. Is $\Nlin(d,d)=O(d^{3/2})$? For one fixed binding and isotropic Gaussian codes, a linear map chosen for that binding retrieves order $d^2/\log d$ associations \cite[Thm.~1]{BKNLL26}, so such a bound would have to use that all bindings share the same keys and values.
\item \emph{Constants.} For equal widths, $(1/8-o(1))d^{3/2}\le\Nid(d,d)\le(4\sqrt2+o(1))d^{3/2}$. What is the limit of $\Nid(d,d)/d^{3/2}$, if it exists?
\item \emph{Very unequal widths.} \Cref{thm:B} needs $B\le s^{D/2}$ for a fixed $D$. For $s=2$ the capacity is $B+1$, below the upper bound $32B\sqrt2+1$. What is the order of $\Nid(d_k,d_v)$ when $s$ is fixed and $B\to\infty$, or when $\log B/\log s\to\infty$?
\item \emph{Transition windows.} \Cref{thm:E} determines $C_d(\varepsilon)$ up to absolute constants. The constants of the transitions at $\Delta\asymp b_d^{-1}$ and $\Delta\asymp d^{-1/2}$ are not known, and neither is the dependence of the constant on $\varepsilon$ in the range $\varepsilon>1$ and in the normalized range $\varepsilon<\sqrt2$.
\item \emph{Margins.} \Cref{thm:D} gives the order of the normalized-margin capacity; its constant is open, in particular near $\gamma\asymp d^{-1/4}$. For a raw margin $\gamma\in(0,1)$, \cref{thm:A,thm:B} give the order $B\sqrt s$, with an upper constant $4\sqrt2(1-\gamma)$ and a lower constant $\max_r(1-1/r-\gamma)/(rD)$, which is of order $(1-\gamma)^2$. Which power of $1-\gamma$ is correct as $\gamma\to1$?
\item \emph{Other reads.} \Cref{thm:rankgap} holds for any fixed coefficient matrix, for instance for reads that use a least-squares decoder. Identification and common-radius capacities of such reads, of reads with nonlinear feature maps, and of reads with finite precision remain to be determined.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{hebbian-attention-capacity}

\end{document}